\documentclass[11pt]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs,booktabs,array,tikz}
\usetikzlibrary{arrows.meta}
\usepackage[hmargin=1.15in,vmargin=1.11in]{geometry}
\usepackage{etoolbox,afterpage}
\makeatletter
\patchcmd{\@setauthors}{\MakeUppercase{\authors}}{\normalfont\small\authors}{}{\PackageError{author}{The author block could not be set}{}}
\makeatother
\usepackage[hidelinks,bookmarksnumbered,linktocpage=true]{hyperref}
\hypersetup{pdftitle={Cocenters and twisted centralizers of Hecke algebras}, pdfauthor={Yifeng Zhang}, pdfkeywords={Hecke algebras, Coxeter groups, cocenters, centralizers}}
\allowdisplaybreaks[2]
\newcommand{\roomfor}[1]{\par
 \ifdim\pagetotal<\pagegoal
  \ifdim\dimexpr\pagegoal-\pagetotal\relax<#1\baselineskip\relax
    \newpage
  \fi
 \fi}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}

\numberwithin{equation}{section}

\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\HH}{\mathcal H}

\newcommand{\Frac}{\operatorname{Frac}}

\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\hexa}[1]{\href{https://hexagonmath.org/#1}{Hexagon:#1}}

\title[Cocenters and twisted centralizers]{Cocenters and twisted centralizers of Hecke algebras}
\author{Yifeng Zhang\\
School of Mathematical Sciences \\
South China Normal University \\
{\tt calvinz314159@gmail.com}}

\date{}
\begin{document}
\begin{abstract}
The cocenter of a Hecke algebra records traces, and parabolic conjugation gives a family of relative versions of this quotient. Diagram twists and singular quadratic parameters affect both representatives and the trace pairing. When these are all units or all zero, we construct bases for twisted partial cocenters and centralizers. For arbitrary parameters, we compute the annihilators of differences of conjugate simple generators in the ordinary cocenter.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}
In a group algebra the cocenter has one basis vector for each
conjugacy class. In the Hecke algebra the length of a representative
matters. Geck and Pfeiffer \cite{GP} develop the finite theory of class
polynomials and character traces, and Ciubotaru and He
\cite[Proposition~3.2 and Theorem~8.1]{CiubHeCoc} give the affine
basis theorem, including twists arising from automorphisms of based
root data. For the equal-parameter extended affine case see
\cite[Theorem~6.7]{HeNieAffine}.
He and Nie study minimal elements of twisted classes in finite
Coxeter groups \cite{HeNieFinite}. For general Coxeter groups the
reduction theory of Marquis
\cite{MarquisCyclic,MarquisStraight,MarquisStructure} provides the
geometric tools for classes of infinite order. For partial conjugation
we use the orbit decompositions of He and Fang--He
\cite{HeDouble,FangHe}.

Francis \cite{FrancisI,FrancisII} gave bases for parabolic
centralizers in finite type and studied reduction in twisted partial
conjugacy classes. Chen \cite[p.~3 and Theorem~5.11]{ChenCentral} formulates the general
cocenter conjecture and constructs centralizers for ordinary parabolic
conjugation. For right-angled groups over an algebraically closed field
of characteristic different from two with $a_s^2+4b_s\ne0$ in the convention $T_s^2=a_sT_s+b_s$, see
\cite[Theorem~6.6]{NPRS}.
He and Schremmer \cite[Theorem~A]{HeSchremmerCoc} prove the
equal-parameter cocenter basis theorem for Weyl groups of split
Kac--Moody groups. They announce a parabolic version with K.~Wu and
ask about independence in the presence of a diagram twist
\cite[\S\S11.6--11.7]{HeSchremmerCoc}.
Here we lift relations among commutators at the group algebra to
prove independence. A double coset recursion then handles an
isomorphism between parabolics even when it does not extend to the
ambient diagram.

The centralizer calculation uses integral Bernstein elements for
the affine center and the geometry of conjugacy classes
\cite{SchmidtIntegral,MarquisRaum,RostamiIncrease}.
The finite $0$-Hecke and nilCoxeter calculations of He, K\"onig
and Brichard \cite{HeZeroCenter,KoenigZero,Brichard} explain the role
of cyclic classes when the quadratic constant terms vanish.
He and Nie \cite[Theorem~0.1]{HeNieZero} give the affine
$0$-Hecke cocenter basis.
We ask when the standard integral form retains its cocenter basis
and when its center maps onto the special fiber. Related questions
for canonical bases and cell filtrations are studied in
\cite{ZFinite,ZAffine}.

For matrix idempotents the support of the trace is related to the
Bass trace problem for group rings \cite{BHTrace,BassComplex}.
For separation of matrix-idempotent classes by traces over an
algebraically closed field, assuming module finiteness over a
finitely generated center, see
\cite[Theorem~2.5 and Corollary~2.7]{HeTrace}.
For right-angled hyperbolic systems compare the pairing of
finite-order delocalized traces with $K_0$ in the reduced Hecke
$C^*$-algebra at positive real parameters \cite[Theorem~C]{NPRS}. For other completions see
\cite{RaumSkalski,OkunScott}.
Here uniform boundedness \cite{CHbound} lets us work with formal
Laurent series. We use the power operation of \cite[Lemma~3.1]{VZ}
and a length estimate to isolate the finite-order coordinates.

Let $(W,S)$ be a Coxeter system with length $\ell$ and Bruhat order
$\le$. Let $H$ be the Hecke algebra over a commutative ring $R$ with
identity, standard basis $T_w$, braid relations and $T_s^2=a_sT_s+b_s$,
where the parameters agree on conjugate simple reflections.
The standard trace $\tau$ is the coefficient of $T_1$.
A parameter-preserving diagram isomorphism $\theta:I\to J$ between
subsets of $S$ induces isomorphisms of parabolic groups and their
Hecke algebras. A partial class is an orbit of
$w\mapsto xw\theta(x)^{-1}$ for $x\in W_I$. Put
\[
\begin{aligned}
 Q(S,I,\theta)&=H/\langle AB-B\theta(A):A\in H_I,\ B\in H\rangle_R,\\
 Z_\theta(H_I)&=\{z\in H:zA=\theta(A)z\text{ for all } A\in H_I\}.
\end{aligned}
\]
The brackets denote the linear span. For $I=S$ and $\theta=1$ this
gives the ordinary cocenter and center. On shortest or longest members
of a class, cyclic classes are the components under length-preserving
steps $w\mapsto sw\theta(s)$ for $s\in I$.

A nonnegative integral weight $L$ assigns equal nonnegative integers
to conjugate simple reflections and extends by addition along reduced
words. A simple conjugacy class is positive if its weight is positive.
For the normalized parameters $a_s=v^{L(s)}-v^{-L(s)}$, $b_s=1$,
put $t=v^{-1}$. The standard integral form is the $\Z[t]$-span of
$t^{L(w)}T_w$. In finite rank choose the cyclotomic splitting field
$k$ of Section~\ref{sub:spchar}. The completion consists of Laurent series
in $t$ whose coefficients are finite $k$-linear combinations of
the $T_w$. Write $c_{\rm tor}(W)$ for the number of conjugacy
classes of finite-order elements.
For the completed algebra we take the continuous cocenter, namely
the quotient by the closure of the linear span of commutators.
The class of a matrix is the class of its matrix trace.

\begin{theorem}[Main theorem]\label{th:main}
Parts {\rm(1)--(4)} hold in arbitrary rank.
\begin{enumerate}
\item Assume all $b_s$ are units. The shortest members of a partial class
have the same image in $Q(S,I,\theta)$. One image per class gives
an $R$-basis. Evaluation of $\tau(T_w z)$ at longest members of finite
partial classes identifies $Z_\theta(H_I)$ with one copy of $R$ per
such class, taken in direct sum. Both bases commute with scalar extension.
\item Assume every $b_s=0$. The partial cocenter has a basis of
standard classes, one for each cyclic class of shortest members.
For each cyclic class $\Sigma$ of longest members of a finite
partial class, put $A_w=\prod(-a_s)$ along a reduced word for $w$
and $A_\Sigma=A_u$ for $u\in\Sigma$. The twisted centralizer has
basis
\[
      Z^0_\Sigma=\sum_{w\le u\text{ for some }u\in\Sigma}
                       (A_\Sigma/A_w)\,T_{w^{-1}} .
\]
Cancel the universal monomials before evaluating the parameters.
\item For any parameters, differences of conjugate simple
generators span a direct summand of the ordinary cocenter.
If $s\ne u$ are conjugate and $2d+1$ is the least bound on the
edge labels $m_{xy}$ along a path from $s$ to $u$ of finite odd
edges, the annihilator of $[T_s]-[T_u]$ is $(b_s^d)$.
\item At a nonnegative integral weight in arbitrary rank,
the cocenter of the standard integral form is free over $\mathbb Z[t]$
if and only if every positive simple conjugacy class is a singleton.
Reduction of the center to $t=0$ is surjective if and only if each
finite irreducible component containing a nonsingleton positive simple
class is of type $I_2(2j+1)$, $A_3$, or $A_4$.
\item In finite rank and at a nonnegative integral weight, the classes
of matrix idempotents over the completed normalized algebra span a
$\Q$-space in the continuous cocenter. A basis consists of
$c_{\rm tor}(W)$ diagonal matrix-unit classes from finite parabolic
subalgebras. Every such trace is supported on finite-order classes.
\end{enumerate}
\end{theorem}

Section~\ref{sec:pre} gives the algebraic and geometric preliminaries.
Section~\ref{sec:cocenter} proves independence for a full diagram
twist. Section~\ref{sub:partialcoc} passes to two parabolics by
recursion on double cosets. Section~\ref{sub:twcentral} treats
centralizers and the two length extrema of a partial class.
Section~\ref{sub:singular} describes singular parameters, annihilators from odd edges
and the standard integral form. Section~\ref{sec:frob} determines the
idempotent trace space and gives an integral trace formula.

\section*{Declaration of AI use}
During the preparation of this work, OpenAI ChatGPT and Codex were used to assist
with literature searches, proof drafting and revision, the development of
computational checks, and manuscript preparation.
The computational methods and their verification records are identified in the text
and the accompanying archive.
The author is responsible for the content of the submitted manuscript.

\section{Preliminary}\label{sec:pre}

\subsection{Coxeter notation and weights}\label{sub:weight}
For $(W,S)$ write $m_{st}$ for the order of $st$, $\ell$ for length,
$\leq$ for Bruhat order and $W_K$ for the standard parabolic subgroup
generated by $K\subseteq S$. A subset $K$ is spherical if $W_K$ is
finite, in which case $w_K$ denotes its longest element.
A dot between factors indicates length additivity.
Write $W^J$ and $\,{}^I W$ for the shortest representatives
of $wW_J$ and $W_Iw$, respectively, and $\,{}^I W^J$ for
the shortest double coset representatives.
We use the exchange condition, subword criterion, lifting property
of Bruhat order and parabolic factorization \cite[Chs.~1--2]{BjBr}.
In particular a shortest coset representative is characterized by
absence of descents on the relevant side.
For $A\subseteq S$ put
$A^\perp=\{s\in S\setminus A:m_{su}=2\text{ for every }u\in A\}$.
Every finite subgroup is contained in a conjugate of a finite
standard parabolic \cite[Proposition~29]{Cass}.
The set $\bar S$ of simple conjugacy classes is determined by the
components of the graph of odd exponents. Put $\Lambda=\Z[\bar S]$,
the free abelian group on this set.
A weight $L$ is obtained from a homomorphism $\Lambda\to\Z$
by assigning to a simple generator its corresponding value.
It extends to $W$ by summing along reduced words, independently of
the choice. Except where specified, $S$ is finite.
For the geometric representation use the real vector space with basis
$\alpha_s$ ($s\in S$) and its invariant symmetric form given by
$(\alpha_s,\alpha_s)=1$ and
$(\alpha_s,\alpha_t)=-c_{st}$ for $s\ne t$, where
$c_{st}=\cos(\pi/m_{st})$ and $c_{st}=1$ when $m_{st}=\infty$.
The action is $s(\beta)=\beta-2(\beta,\alpha_s)\alpha_s$.
We use the standard positivity and inversion criteria
\cite[\S\S5.3--5.7]{Humphreys}. A simple reflection sends a positive
root other than its own simple root to a positive root, and a reduced
word $s_1\cdots s_r$ has inversion set
$\{s_1\cdots s_{i-1}(\alpha_{s_i}):1\le i\le r\}$, the positive
roots sent to negative roots by its inverse. Write
$\operatorname{supp}(w)$ for the simple letters occurring in a reduced
word. The word property makes this choice independent.

In a finite Coxeter group an elliptic conjugacy class is one
disjoint from all proper standard parabolics. For $J\subseteq S$
and an elliptic class $\mathcal E$ in $W_J$, its shortest elements
form a cyclic class of shortest elements of the ambient conjugacy
class. This parametrizes the shortest cyclic classes by pairs
$(J,\mathcal E)$. Two pairs give the same ordinary conjugacy class
precisely when conjugation by an element of $W$ carries one pair
to the other, including its simple system
\cite[\S3.2, Proposition~3.1 and Corollary~3.2]{HeZeroCenter}.

\subsection{Hecke algebras and traces}\label{sub:hecke}
For parameters $a_s,b_s$ constant on simple conjugacy classes,
the Hecke algebra has standard basis $T_w$ with
$T_s^2=a_s T_s+b_s$, the Coxeter braid relations, and
$T_w=T_{s_1}\cdots T_{s_r}$ for any reduced word of $w$.
Equivalently, $T_1$ is the identity and
\[
 T_wT_s=\begin{cases}T_{ws},&\ell(ws)>\ell(w),\\
 a_sT_w+b_s T_{ws},&\ell(ws)<\ell(w).\end{cases}
\]
The left-hand rule is analogous. If $b_s$ is a unit,
$T_s^{-1}=b_s^{-1}(T_s-a_s)$. The product $b_w$ of the $b_s$ on a
reduced expression is well defined by the braids.
The coefficient-of-identity trace $\tau(T_w)=\delta_{w,1}$ satisfies
$\tau(T_xT_y)=b_x\delta_{x,y^{-1}}$, by induction on length from the
multiplication rule. Write $[h]$ for a cocenter image.
For a nonnegative integral weight $L$ use the normalized algebra
$\HH_L$ over $\Z[v,v^{-1}]$ with
$a_s=v^{L(s)}-v^{-L(s)}$, $b_s=1$.
The degree of a Laurent polynomial is its largest exponent
(the zero polynomial has degree $-\infty$), and the degree of a
Hecke element is the maximum degree of its standard coefficients.
Chen and Hu \cite[Theorems~1.3--1.5, (1.2)--(1.3)]{CHbound}
bound the number of retained descents in a standard product
uniformly in the factors in finite rank. In particular
\[
 M(L)=\sup_{x,y\in W}\deg(T_xT_y)<\infty.
\]
The bound also applies at zero weights, since a path retaining a
zero-weight descent contributes zero.

\subsection{Zero weights}\label{sub:zero}
Suppose $L$ vanishes exactly on $I\subseteq S$. Put $G=W_I$ and
$\widetilde S=\{gsg^{-1}:g\in G,\ s\in S\setminus I\}$.
By Gal \cite[Proposition~2.1]{Gal} and Bonnaf\'e and Dyer
\cite[Theorem~1.1 and Corollaries~1.3--1.4]{BonDyer},
$(\widetilde W,\widetilde S)$ is a Coxeter system, where
$\widetilde W=\langle\widetilde S\rangle$, and $W=\widetilde W\rtimes G$.
The map $\rho_I:W\to G$ is the projection.
The induced weight is $L(gsg^{-1})=L(s)$, and for $w=xg$ the
$\widetilde S$-length of $x$ counts letters outside $I$ in any
reduced expression for $w$.
The normalized Hecke algebra decomposes as the crossed product by
$G$ \cite[Proposition~2.10(a)--(b) and (2.11)]{BonSemi}, with
\begin{equation}\label{eq:zero}
 T_{xg}=\widetilde T_x T_g,\qquad
 T_{xg}T_{yh}=\widetilde T_x\widetilde T_{gyg^{-1}} T_{gh}
 \quad(x,y\in\widetilde W,\ g,h\in G).
\end{equation}
Each $g\in G$ acts on the reflection subgroup's simple system by a
diagram automorphism preserving the induced weight.

\subsection{Minimal length in a conjugacy class}\label{sub:torpre}

Write $c_{\rm tor}(W)$ for the number of conjugacy
classes of finite order elements, including the
identity. This number is finite by the finite
subgroup theorem recalled in Section~\ref{sub:weight}.
We use the following results of Marquis
\cite[Theorem~A, Definitions~3.1--3.4 and
Lemma~3.5]{MarquisCyclic}.
\begin{enumerate}
\item Each element can be brought to minimal length
in its conjugacy class by steps $w\mapsto sws$ for
$s\in S$ which do not increase length. The steps
can be taken to be cyclic shifts of reduced words.
\item Two elements of minimal length in one class
are connected by elementary strong conjugations.
In such a step $w'=x^{-1}w x$ has the same length
as $w$, and $w x$ or $x^{-1}w$ adds lengths.
\end{enumerate}
A diagram automorphism $\theta$ permutes $S$
and preserves all exponents. Extend length to
$W\rtimes\langle\theta\rangle$ by
$\ell(w\theta^i)=\ell(w)$.
We use the following facts for this extension,
as in \cite[\S\S2.2--2.5]{MarquisStructure}.
The Davis complex is a proper complete
$\mathrm{CAT}(0)$ space on which these elements
act by isometries. Its closed chambers are
$w C_0$, with $\theta C_0=C_0$. A gallery is
a sequence of successively adjacent chambers.
The gallery distance is the number of walls
separating its endpoints. Each wall is the
fixed set of a reflection and has two sides.
It is closed and convex. Only finitely many walls
contain any given point, since its stabilizer is
finite. A geodesic segment meeting a wall in more
than one point lies entirely in the wall
\cite[Lemma~3.4]{NoskovVinberg},
\cite[\S2.4]{MarquisStraight}.
For $g\in W\rtimes\langle\theta\rangle$ the set
\[
 \operatorname{Min}(g)
     =\{x:d(x,gx)=\inf_y d(y,gy)\}
\]
is nonempty, closed and convex. It is the fixed set
for $g$ of finite order and the union of the axes
of $g$ otherwise. An axis is a geodesic line on
which $g$ acts by a nonzero translation.
Distance to a nonempty convex set is convex along
a geodesic, by applying convexity of distance
between geodesics to a segment joining two
approximating points in the set.

In the coset $W\theta$ take conjugation by $W$.
For the twisted analogue of the length reduction,
we recall the precise inputs. A chamber $C=cC_0$
represents $c^{-1}g c$ of length the gallery
distance from $C$ to $gC$. For $g$ of infinite
order, one can pass from any chamber to a
prescribed minimizing chamber with these lengths
nonincreasing. Each step either joins adjacent
chambers or lies in a common spherical residue
whose stabilizer in $W$ is normalized by $g$. In the
second case the target chamber already minimizes
the gallery distance to its image under $g$.
Here a spherical residue is a translate of the
chambers of a finite standard parabolic. See
\cite[Lemma~6.8(4), its proof and Remark~6.9]{MarquisStructure}.
For a spherical $I$, an element normalizing $W_I$
has the form $u n$ with $u\in W_I$ and $n$ normalizing
$I$ and shortest on both sides, by
\cite[Lemma~4.3 and Remark~4.4]{MarquisStructure}.
For an irreducible nonspherical $J$ we use a different consequence of
the normalizer theory. Write $J^\perp$ for the letters outside $J$
commuting with it. If $d$ is shortest in $d W_J$ and $dJd^{-1}=I\subseteq S$,
then
\begin{equation}\label{eq:nonsph}
                    I=J,\qquad d\in W_{J^\perp}.
\end{equation}
Indeed $d$ carries the simple roots of $J$ to those of $I$ by
\cite[Lemma~3.7]{ParisComm}. In Deodhar's factorization
\cite[Proposition~5.5]{DeodharRoots}, as stated in
\cite[Proposition~3.8]{ParisComm} and
\cite[Definition~3.1.1 and Theorem~3.1.3]{Krammer}, the first
letter added to $J$ must lie in a spherical component of the
enlarged set. It must therefore commute with all of $J$.
The corresponding factor is that letter alone and fixes the
simple roots of $J$. The same argument applies at every step.

In a finite Coxeter group every twisted class
reduces by length-nonincreasing simple twisted
conjugations to minimal length. Its minimal elements
are strongly conjugate in the extended group, with
conjugators in the finite Coxeter group
\cite[Theorems~3.1 and~3.2]{HeNieFinite}.

In particular a finite order class has a minimal
representative in a finite standard parabolic.
Start in such a parabolic and use cyclic shifts.

Recall that $n$ is straight if
$\ell(n^j)=j\ell(n)$ for all positive integers $j$.
In every infinite order class there is a minimal
representative
\begin{equation}\label{eq:torstraight}
        u=n\cdot a,\qquad a\in W_I,\qquad
        n I n^{-1}=I,\qquad W_I\text{ finite},
\end{equation}
where $n$ is straight and shortest on both sides
with respect to $W_I$. We spell out how to use
\cite[Lemma~2.1, Definition~4.1 and Proposition~6.2
with its proof]{MarquisCyclic} for this assertion.
For an infinite order element $w$, take an open
segment of an axis of $w$ lying in one open cell
of the Davis complex. The chambers containing
this segment form a spherical residue. Project
a chamber $D$ minimizing the gallery distance
from $D$ to $wD$ onto this residue. By that
proposition the projected chamber $v C_0$ is
still minimizing, where $C_0$ is the fundamental
chamber. Hence $u=v^{-1}wv$ has minimal length.
In the coordinates based at this chamber the
proof of the proposition gives $u=n a$, where
$W_I$ stabilizes the residue and $n$ preserves
the set of simple roots of $I$. It proves that
$n$ is straight. Preservation of the simple roots
gives the two minimality conditions and the
normalization in~\eqref{eq:torstraight}.

\subsection{Chamber geometry and the affine center}\label{sub:twcinput}

We record the inputs for Section~\ref{sub:twcentral}.
In the Davis complex of Section~\ref{sub:torpre},
the open sides of a wall are convex
\cite[Lemma~2.4]{MarquisRaum}. Suppose $W$
is infinite irreducible of finite rank with all
proper standard parabolics finite. For each chamber
$C$ let $p_C$ be its barycenter, the vertex indexed
by $C$ in the Cayley graph. The convex hull of the
$p_D$ for $D$ adjacent to $C$ contains a neighborhood
of $p_C$, and geodesic segments extend to lines
\cite[Lemma~2.5]{MarquisRaum}.
In any infinite irreducible Coxeter group of finite
rank, a nonidentity element has finite conjugacy
class precisely in affine type when it is a
translation \cite[Lemma~4.6]{MarquisRaum}.

In irreducible affine type use the realization
$W=Q^\vee\rtimes W_0$ with coroot lattice $Q^\vee$,
finite Weyl group $W_0$ and walls
$\langle\alpha,v\rangle=k$ for roots $\alpha$ and
integers $k$ \cite[Ch.~4]{Humphreys}. The coweight
lattice $P^\vee$ consists of the vectors pairing
integrally with every root. This includes the
infinite dihedral case. Every diagram automorphism
acts by an isometry fixing the fundamental alcove
setwise. Indeed the facet permutation preserves
the Gram matrix of the inward unit normals and
can be realized by an orthogonal transformation
about the incenter, since all facets are equidistant
from it. A translation by $\lambda\in P^\vee$
has length $\sum_{\alpha>0}|\langle\alpha,\lambda\rangle|$
by counting separating walls.

We use the following consequence of Schmidt's
integral Bernstein theorem
\cite[Theorems~1.9.1 and~2.6.3, Examples~2.1.3(i)
and~2.2.1]{SchmidtIntegral}. Let
$Q^\vee\subseteq X\subseteq P^\vee$ be a lattice
and $\widetilde W=X\rtimes W_0$. Its extended Hecke
algebra is the crossed product by the alcove
stabilizer. The relations are $T_s^2=a_sT_s+b_s$
over a commutative ring with identity, with both parameters
invariant under conjugacy in $\widetilde W$. For a $W_0$-orbit
$\Gamma$ of translations there is a central element
\[
          \sum_{u\in\Gamma} T_u
                +\text{terms of strictly smaller length}
\]
supported on $W u$ for any $u\in\Gamma$. To see the
normalization, take the trivial auxiliary kernel and
interchange Schmidt's two parameter letters. Sum
the integral Bernstein elements over $\Gamma$.
For a reduced expression $u=s_1\cdots s_r\omega$
with $\ell(\omega)=0$, each summand is a product
of factors $T_{s_i}$ or $T_{s_i}-a_{s_i}$ followed
by $T_\omega$. This gives both the stated leading
term and the coset condition. All the translations
in $\Gamma$ have the same image modulo $Q^\vee$,
since a simple reflection changes a coweight by
an integral multiple of a coroot.
These orbit sums form a basis of the center. The integral
construction in \cite[Theorems~1.9.1 and~2.6.3]{SchmidtIntegral}
does not require the $b_s$ to be invertible. Since the same
products define the summands after specialization, the basis
specializes to the corresponding basis.

We also recall two facts about finite groups. We use
the classification of their irreducible diagrams
\cite[Ch.~2]{Humphreys} and the signed permutation model
of $B_n$ \cite[\S8.1]{BjBr}. In this model the end
generator on the edge of label four changes the sign
of the first entry, and the other simple generators
are adjacent transpositions. Two signed permutations
are conjugate exactly when their cycles have the same
lengths and signs, counted with multiplicity. Indeed
a cycle sign is the product of its edge signs. After
relabelling the cycles, conjugation by independent
changes of sign at the vertices puts all minus signs
on prescribed single edges of the negative cycles
and makes every positive cycle unsigned.

A cyclic class among the shortest or longest elements
of a twisted class means a component under simple
twisted conjugations preserving length. For $S_n$
with no twist the cyclic classes of longest elements
of a given cycle type are indexed by the distinct
orderings of its even parts. This is
\cite[Definition~15, Theorem~18 and Remark~29]{KoenigZero}
in the journal numbering. Compare Theorem~3.5 and Remark~3.16
of the preprint.
Compare the dimension formula
\cite[\S5.1]{Brichard}, \cite[Corollary~21]{KoenigZero}.

\subsection{Finite parabolic character matrices}\label{sub:spchar}

Let $\mathcal F$ be the set of maximal spherical subsets
of $S$, including $\varnothing$ if $S$ is empty. Fix
a positive integer $m$ divisible by every finite $m_{sr}$
and take $k=\Q(\zeta_m)$, with $\zeta_m$ a primitive
$m$th root of unity. This field contains all
$\cos(2\pi/m_{sr})$ for finite $m_{sr}$, so splits every
finite standard parabolic by \cite[Theorem~6.3.8]{GP}.
Use the Laurent ring $R=k[\Lambda]$, writing its
monomials as $z^\lambda$. In $W_J$ use the parameters
$z^{[s]}$ for the ambient conjugacy classes $[s]\in\bar S$.

For each $J\in\mathcal F$ there is an algebra map from the
Hecke algebra of $W_J$ over $R$ to $R[W_J]$, equal to the identity
at $z=1$ and an isomorphism over $\Frac R$. This is
\cite[Theorem~2.12 and Corollary~5.5]{Giso}, which allows
any weight function with group ring a domain. Composing
with the ordinary irreducible matrix representations over
$k$ gives matrices with entries in $R$. Denote their
characters by $\chi$ and their dimensions by $d_\chi$.
The determinant of the algebra map evaluates to one at
$z=1$. Thus after imposing any relations
$z^\lambda=v^{L(\lambda)}$ for integral $L$, the matrices
still give a split system over $k(v)$, including when some
weights vanish or some parameters become equal.

For each such character use the Schur element
\begin{equation}\label{eq:spcharacter}
 s_{J,\chi}=\frac1{d_\chi}\sum_{u\in W_J}
    \chi(T_u)\chi(T_{u^{-1}}),\qquad
 \tau_J^{\rm std}=\sum_\chi s_{J,\chi}^{-1}\chi .
\end{equation}
Here $\tau_J^{\rm std}$ is the coefficient of $T_1$ in
the finite Hecke algebra. These are the orthogonality
relations in \cite[\S3]{Giso} for the dual bases
$T_u,T_{u^{-1}}$. In particular $s_{J,\chi}\in R$ and
$s_{J,\chi}(1)=|W_J|/d_\chi$.
All matrices and Laurent polynomials in this construction
are defined over the ring of integers of $k$ with finitely
many rational primes inverted.

\subsection{Two constructions with commutators}\label{sub:cocpre}
For an algebra $U$ over a commutative ring and a $U$-bimodule $M$,
the first Hochschild differential is
$M\otimes U\to M$, $x\otimes y\mapsto xy-yx$, with tensor products
over the coefficient ring. Its cokernel is $M/[U,M]$.
Boundaries in degree one are generated by
$xy\otimes u-x\otimes yu+ux\otimes y$ for $x\in M$, $y,u\in U$.
For the group-algebra interpretation by conjugacy classes see
\cite[\S7.4]{Loday}. We use the boundary formulas with a twisted
bimodule. The lifting argument only needs finite chains even when
$W$ is infinite.

Over a ring of characteristic $p>0$, with $p$ prime, the power
operation on $U/[U,U]$ is the additive Frobenius-semilinear map
$[x]\mapsto[x^p]$ \cite[Lemma~3.1]{VZ}. The class of a matrix over
$U$ is the image of its diagonal sum. Cyclic interchange of factors
preserves this class. We will use the power operation on matrices
and subsequently on the continuous quotient.
\section{Conjugacy and the cocenter}\label{sec:cocenter}

For a trace on an algebra, conjugating by a unit
does not change the trace. In a Hecke algebra
a conjugation in the underlying Coxeter group
need not act this way on the standard basis.
We first specify the conjugations that suffice
for trace computations. The basis theorem below
also determines the possible coordinates of the
class of a matrix idempotent after completion in
Section~\ref{sec:frob}.

\subsection{Reduction and power traces}\label{sub:cocreduce}

\begin{lemma}[Power traces on minimal representatives]\label{lem:torpowers}
Let $(W,S)$ have finite rank, let $L$ be a nonnegative integral
weight, and work in the normalized algebra $\HH_L$ of
Section~\ref{sub:hecke}, where $b_s=1$ for every $s\in S$.
We allow scalar extension from $\Z[v^{\pm1}]$.
Choose one element $u$ of minimal length in each
conjugacy class of $W$. The images of their $T_u$
span the cocenter of the Hecke algebra, the quotient
by the additive span of all commutators. If $u$
has infinite order then
\begin{equation}\label{eq:torvanish}
                     \tau(T_u^j)=0\qquad(j\ge1).
\end{equation}
Both statements hold on extension or reduction of
the coefficient ring.
\end{lemma}
\begin{proof}
We recall the reduction to keep track of power
traces and of the coefficient ring.
An elementary strong conjugation as in
Section~\ref{sub:torpre} gives
$T_wT_x=T_xT_{w'}$ or
$T_{x^{-1}}T_w=T_{w'}T_{x^{-1}}$.
All standard basis elements are invertible,
so the two basis elements have the same image
in the cocenter and all their power traces agree.
A cyclic shift preserving length also gives
conjugate basis elements, by moving the initial
or final invertible factor to the other end.
A shortening step has $w=s\cdot z\cdot s$ and
in the cocenter gives
\[
    T_w\equiv T_s^2 T_z
         =T_z+(v^{L(s)}-v^{-L(s)})T_{s z}.
\]
Both indices on the right are shorter. Apply
induction on length after the cyclic shifts
of Section~\ref{sub:torpre}, using strong
conjugation for the minimal representatives.
For the power traces use the representative~\eqref{eq:torstraight}.
The straight-normalizer calculation of
\cite[round~4, \emph{Closed Hecke masks}, \S2]{TangNotes}
gives, with $\HH_I$ the finite parabolic algebra,
\[
            T_u^j\in T_n^j\HH_I=T_{n^j}\HH_I .
\]
Indeed $T_n$ conjugates $T_s$ to $T_{n s n^{-1}}$ for $s\in I$,
so the parabolic factors may be collected on either side.
For a related trace bound for bounded finite-dimensional
$*$-representations with a positive form see
\cite[round~14, \emph{Minimal conjugacy traces}, \S\S1--2]{TangNotes}.
Here $n\ne1$ since $u$ has infinite order.
Straightness implies $n^j\notin W_I$ for
every $j\ge1$. Thus
$\tau(T_{n^j}T_b)=0$ for every $b\in W_I$ by
standard basis orthogonality.
\end{proof}

Invertibility is essential for identifying shortest representatives.
Example~\ref{ex:zeroA} exhibits two different images in the same
reflection class when the constant terms vanish.
\subsection{Twisted cocenters}\label{sub:cocbasis}

For finite Coxeter groups the theory of shortest representatives
and class polynomials, including full twists, is developed in
\cite{GPchar}, \cite[\S7]{GKP}. See
\cite[Propositions~2.2, 2.4 and Theorem~2.3]{HeZeroCenter} for
the nonzero equal-parameter case. For the corresponding finite
center compare \cite[Theorem~5.2]{GRcenter} and
\cite[Theorem~2.5]{HeZeroCenter}.
We prove the cocenter basis conjecture of
\cite[p.~3]{ChenCentral}, including the twist raised
in \cite[\S11.7]{HeSchremmerCoc}. For automorphisms $\theta$
of finite order induced by based root data, compare the affine
case of \cite[Proposition~3.2 and Theorem~8.1]{CiubHeCoc}.
In the summand corresponding to a generator $\theta$ of the
cyclic group, passing to further coinvariants adds no relation
since $a-\theta(a)=a\cdot1-1\cdot\theta(a)$ already vanishes.
At the group level $w$ and $\theta(w)$ are in the same twisted
class, by taking $x=w^{-1}$.
For the untwisted case compare \cite[Theorem~6.6]{NPRS} in right-angled
type and \cite[Theorem~A]{HeSchremmerCoc} for the
Weyl group of a split Kac--Moody group at equal
parameters. We need a statement that survives change
of characteristic, including at parameters that become
equal or specialize to the group algebra.

Let $R$ be a commutative ring with identity and
$H_R$ the Hecke algebra with its standard basis and
relations
\[
                 T_s^2=a_sT_s+b_s,\qquad
               a_s\in R,\quad b_s\in R^\times ,
\]
where both parameters are constant on conjugate
simple reflections. The braid relations are unchanged.
Fix a diagram automorphism $\theta$ preserving these
parameters. It acts on $H_R$ by $\theta(T_w)=T_{\theta(w)}$.
Its twisted cocenter is the module
\[
 H_R/[H_R,H_R]_\theta,\qquad
 [H_R,H_R]_\theta=
       \operatorname{span}_R\{ab-b\theta(a):a,b\in H_R\}.
\]
A twisted class is an orbit of the action
$w\mapsto xw\theta(x)^{-1}$ for $x\in W$.
Identify it with a $W$-conjugacy class in $W\theta$.
In the crossed product, put $T_{w\theta^i}=T_w\theta^i$,
with multiplication determined by $\theta a=\theta(a)\theta$.
Multiplication by $\theta$ identifies the displayed
module with
\[
               H_R\theta/[H_R,H_R\theta] .
\]
Here the denominator is spanned by ordinary commutators
of the two indicated spaces. Thus conjugation by units
of $H_R$ preserves classes in this quotient.

\begin{theorem}[Cocenter basis]\label{th:cocbasis}
For each twisted class the images of the $T_w$ with
$w$ of minimal length in the class coincide. Taking
one such image per class gives an $R$-basis of the
twisted cocenter. This holds for every finite-rank
Coxeter system and is preserved by arbitrary scalar
extension.
\end{theorem}

The group-theoretic reduction is due to Marquis in the form
recorded in \cite[Theorem~5.2]{ChenCentral}. We make explicit
the steps in spherical residues used again in
Section~\ref{sub:singface}. Independence will follow by
lifting cycles of a graph.

\begin{lemma}\label{lem:twistedspan}
Working in $W\theta$, one can pass from any element
to any given minimal representative of its class
using simple conjugations not increasing length
and elementary strong conjugations by elements of $W$.
Thus the minimal elements give the asserted common
classes and these span the twisted cocenter.
\end{lemma}
\begin{proof}
For an infinite order element $g$ use the chamber
sequence of Section~\ref{sub:torpre}. An adjacent
step is simple conjugation. At a step inside a
spherical residue, use the first chamber as base
chamber. The element in these coordinates has
the form $u n$ of that section. The target is
$u'n$, with $u'$ twisted conjugate to $u$ in
$W_I$ for the automorphism induced by $n$. The target
has minimal length in the full class, hence $u'$
has minimal length in its twisted class. Apply the
finite twisted theorem there. Appending $n$ preserves
each length comparison and each strong conjugation,
since lengths add and $n$ permutes $I$.

For a finite order $g$ apply the result just proved
in $W\times I_2(\infty)$, extending $\theta$ trivially
on the second factor. Pair $g$ and the target with
the same product of the two distinct dihedral generators.
This product has infinite order and minimal conjugacy
length two, since every element of length at most one
has finite order. The paired target is minimal, and
projection to the first factor gives the desired
sequence. In fact at a strong conjugation the two
component lengths add in the indicated multiplication
separately. The second component always has length two,
since the conjugates of the dihedral product are that
product and its inverse.

In a strong step the corresponding basis elements in
$H_R\theta$ are conjugate by a unit of $H_R$.
At an equal length simple step this also follows
directly by moving a simple factor from one end
to the other, or using the length-additive product.
A shortening is $s\cdot u\cdot s\mapsto u$ with
$u\in W\theta$. Its reduction gives
\[
              T_{s u s}\equiv b_s T_u+a_s T_{u s}.
\]
Both terms have smaller length. Induction proves
spanning and minimal representatives are linked
using only equal length steps.
\end{proof}

We now construct the necessary commuting lifts. We use
the same choice of chamber for both elements.

\begin{lemma}\label{lem:coccommute}
Suppose $g\in W\theta$ and $h\in W$ commute. There are $c\in W$ and
integers $m>0$, $N\ge0$ with $\theta^N=1$
such that, writing
$a=c^{-1}gc$ and $b=c^{-1}h^m g^N c$,
\[
                      \ell(ab)=\ell(a)+\ell(b).
\]
For fixed $g$ the same $c,m$ work for every such $h$ and
all sufficiently large multiples $N$ of $m$, with threshold
depending on $h$.
\end{lemma}
\begin{proof}
Here $S$ is finite, so the diagram automorphism has finite order
and the set of walls is countable.
Put $F=\operatorname{Min}(g)$. Choose $x\in F$
such that every wall through $x$ contains $F$.
Indeed a wall which does not contain $F$ has
intersection with $F$ of empty relative interior.
Otherwise a segment in $F$ from an interior point
of the intersection to a point outside the wall
would have an initial subsegment in the wall,
contrary to Section~\ref{sub:torpre}. Apply the Baire
category theorem to the complete space $F$ and the
countably many walls.

Both $g$ and $h$ preserve $F$, hence permute the finite
set of walls containing $F$ and their sides. Choose
$m>0$ with $\theta^m=1$ such that $g^m$ and $h^m$ preserve every one
of those sides. In fact take $m$ divisible by the order of
$\theta$ and the exponent of the permutation group of that
finite set of sides. This choice is independent of $h$.
Take a chamber $C=cC_0$ containing
$x$ and put $k=h^m g^N$ for a large multiple $N$
of $m$. A wall containing $F$ cannot separate $gC$
from $gkC$, since $k$ preserves the sides and
$gk=kg$.

Consider any other wall separating $C$ from $gC$.
Neither $x$ nor $gx$ is on this wall, so it separates
$x$ and $gx$. In particular $g$ has infinite order.
On the axis through $x$ the distance to the wall is
zero at the crossing and positive at $gx$. By convexity
it tends to infinity in the forward direction.
The points $g^{N+1}x$ and $gk x$ are a fixed distance
$d(x,h^m x)$ apart. Thus for all sufficiently large
$N$, $gk x$ is on the same open side as $gx$.
There are only finitely many separating walls to
consider. For such an $N$ no wall separates both
$C,gC$ and $gC,gkC$. The gallery distances therefore
add, giving the assertion.
\end{proof}

The power of $h$ matters even in finite type. In $I_2(4)$
take $\theta=1$, $g=w_0=(st)^2$ and $h=s$. If $m=1$,
then $a=w_0$ is central and $b\ne 1$ for every $c,N$.
Thus $\ell(ab)=\ell(w_0)-\ell(b)$, whereas $m=2$ and $N=0$
give $b=1$.

Let $\mathcal I$ be the set of $\theta$-orbits of
simple conjugacy classes and denote the orbit of $s$
by $i(s)$. Start with the normalized relations
\[
   R_0=\Z[\xi_i:i\in\mathcal I],\qquad
   T_s^2=1+\xi_{i(s)} T_s .
\]
This algebra is free on the standard basis, for example
by taking its $R_0$-span in the algebra with independent
Laurent parameters via $\xi_i=z_i-z_i^{-1}$.
The substitution is injective by the highest monomials.
Put $K=\Q(A_i:i\in\mathcal I)$, with independent
indeterminates $A_i$, and embed $R_0$ in $K[z]$
by $\xi_i\mapsto z A_i$. Let $H$ be the algebra so
obtained over $K[z]$. Then $H/zH=K[W]$.

For $U=H$ or $K[W]$ take the map over its coefficient
ring
\[
 \partial_U:U\theta\otimes U\longrightarrow U\theta,
          \qquad x\otimes y\longmapsto xy-yx .
\]
Its image is the commutator submodule used above.
Let $B_U$ be the span of
\begin{equation}\label{eq:cocboundary}
 xy\otimes u-x\otimes yu+ux\otimes y,\qquad
                         x\in U\theta,\quad y,u\in U.
\end{equation}
By associativity $B_U\subseteq\ker\partial_U$.
These are the boundaries of Section~\ref{sub:cocpre} for $M=U\theta$.

\begin{lemma}\label{lem:coclifting}
Reduction modulo $z$ maps $\ker\partial_H$ onto
$\ker\partial_{K[W]}$.
\end{lemma}
\begin{proof}
The elements of~\eqref{eq:cocboundary} lift by
choosing arbitrary lifts of their three factors.
For $g\in W\theta$, $h\in W$ put
\[
     E(g,h)=gh^{-1}\otimes h,\qquad
     \partial_{K[W]}E(g,h)=g-hgh^{-1}.
\]
These tensors are a basis. Regard $E(g,h)$ as the
edge from $g$ to $hgh^{-1}$. Modulo $B_{K[W]}$
we have
\begin{equation}\label{eq:cocconcat}
  E(g,hk)\equiv E(g,k)+E(kgk^{-1},h)
\end{equation}
by taking $(x,y,u)=(gk^{-1}h^{-1},h,k)$
in~\eqref{eq:cocboundary}. Thus $E(g,1)$ vanishes
modulo these boundaries, and reversal changes
the sign. Every finite chain of zero boundary
is a linear combination of closed walks. Indeed
take a spanning forest in its finite graph, remove
each edge outside the forest by subtracting a
multiple of its fundamental cycle, and use that
no nonzero cycle is supported on a forest.
Equation~\eqref{eq:cocconcat} reduces each closed
walk to an $E(g,h)$ with $gh=hg$.

Take $c,m,N,a,b$ of Lemma~\ref{lem:coccommute}.
We have $a\in W\theta$, $b\in W$ and $ab=ba$.
Length additivity gives $T_a T_b=T_b T_a$ in the
crossed product. All standard elements are units.
The commuting units
\[
      X=T_c T_a T_c^{-1},\qquad
      Y=T_c T_b T_a^{-N}T_c^{-1}
\]
lie in $H\theta$ and $H$ respectively, since
$\theta^N=1$. Their reductions are $g$ and $h^m$.
Thus $XY^{-1}\otimes Y$ lifts $E(g,h^m)$ and
belongs to $\ker\partial_H$. The vertex of the
loop is still $g$, so~\eqref{eq:cocconcat} gives
$E(g,h^m)\equiv m E(g,h)$ modulo $B_{K[W]}$.
Divide by $m$ in $K$ and use the lifts of
\eqref{eq:cocboundary}.
\end{proof}

For the same $I_2(4)$, in the group algebra over $\mathbb F_2$
consider the functional on edges
\[
        E(v,u)\longmapsto \mathbf{1}_{\{v=w_0\}}\,(\ell(u)\bmod 2).
\]
It kills every boundary in~\eqref{eq:cocboundary} by
centrality of $w_0$ and additivity of length modulo two.
It separates $E(w_0,s)$ from $E(w_0,s^2)$. Thus the passage
from the multiple to the original loop in this proof takes
place over the auxiliary field, before scalar extension.

\begin{proof}[Proof of Theorem~\ref{th:cocbasis}]
Lemma~\ref{lem:twistedspan} gives spanning. For
independence over $R_0$ it suffices by the embedding
$R_0\hookrightarrow K[z]$ to work in $H$.
Suppose
\[
       \sum_u f_u(z) T_u\theta=\partial_H q,
       \qquad q\in H\theta\otimes H,\qquad f_u\in K[z],
\]
where $u$ ranges over the chosen representatives
and only finitely many terms occur. At $z=0$ the
group algebra quotient has basis the twisted classes,
since the boundaries of edges identify exactly the
vertices in each component. Thus $z$ divides every
$f_u$ and $q\bmod z$ belongs to the kernel.
By Lemma~\ref{lem:coclifting} subtract from $q$ a
member of $\ker\partial_H$ with that reduction.
The new tensor is divisible by $z$. Divide the
identity by $z$, using freeness of $H\theta$.
Iteration proves that all $f_u$ vanish.
The free $R_0$-module on the twisted classes therefore maps
isomorphically onto the universal twisted cocenter. Tensor this
isomorphism with the desired coefficient ring. Formation of
$\operatorname{coker}\partial$ commutes with tensor products,
so this gives the basis for every specialization with $b_s=1$.
The division by $m$ in the lifting lemma took place only in $K$.

In general adjoin one square root $d_i$ of
$b_s$ for each $i=i(s)$, by imposing the corresponding
monic quadratic equations. The extension is free
of positive rank over $R$, hence faithfully flat.
The generators $d_{i(s)}^{-1}T_s$ satisfy the normalized
relations with coefficients $a_s/d_{i(s)}$.
They still satisfy the braids, since in an odd braid
the two generators are conjugate. The change is
$\theta$-equivariant and scales each standard basis
element by a unit. Independence descends to $R$.
\end{proof}

\begin{example}\label{ex:coctw}
Let $W=I_2(\infty)$ on $s,t$, with $\theta$
exchanging them. Put $r=st$ and use common parameters
$a,b$. Twisted conjugation of $r^j$ by $r^m$ gives
$r^{j+2m}$, and by $s$ gives $r^{1-j}$. Hence all
rotations have the class of $1$. For the reflections
$r^j s$, twisted conjugation by $r$ fixes each one,
and by $s$ replaces $j$ by $-1-j$. Thus the basis is
$[1]$ and $[T_{r^j s}]$ for $j\ge0$. In particular
\[
        [T_{st}]=[T_t^2]=b[1]+a[T_t],\qquad
                         [T_t]=[T_s].
\]
The relation follows by moving the first $s$
to the end as $t$.
\end{example}

\begin{example}\label{ex:twA}
In type $A_2$ on $s,t$, with the diagram automorphism interchanging
$s$ and $t$, multiplication of an index on the right by $w_0=sts$
identifies twisted conjugacy with ordinary conjugacy. The three
twisted classes are therefore $\{1,st,ts\}$, $\{s,t\}$ and
$\{w_0\}$. With common parameters $a,b$, a basis of the twisted
cocenter is $[1]$, $[T_s]$, $[T_{w_0}]$. The nonminimal standard
vectors satisfy
\[
 [T_{st}]=[T_{ts}]=a[T_s]+b[1],\qquad [T_t]=[T_s].
\]
The second and third classes illustrate that both multiple
minimal representatives and singleton twisted classes can occur.
\end{example}

\section{Twists between two parabolic subgroups}\label{sub:partialcoc}

For untwisted partial conjugation Chen
\cite[Table~2 and Proposition~5.9]{ChenCentral}
attributes the general basis problem to work of
He, Schremmer and Wu listed there as in preparation.
For a crystallographic Coxeter system and the equal
parameter algebra over $\mathbb Z[q^{\pm1}]$, the
untwisted parabolic basis theorem is announced by
He and Schremmer as joint work with K.~Wu
\cite[Theorem~11.6]{HeSchremmerCoc}. They raise
the question of independence for the full diagram
twist in \cite[\S11.7]{HeSchremmerCoc}. Here we
reduce the case of two possibly different parabolics
to full twists. The orbit description is related
to He's decomposition by twisted partial conjugation
\cite[\S2]{HeDouble}, \cite[Theorem~1.1]{FangHe}.
For the reduction of group elements when the
parabolics agree see also
\cite[Corollary~5.3]{ChenCentral}.

Use the algebra $H=H_R$ of Section~\ref{sub:cocbasis}. Let $I,J\subseteq S$ and let
$\theta:I\to J$ be an isomorphism of Coxeter diagrams
preserving both parameters. It induces isomorphisms
of the groups and algebras of the parabolics. We
allow $\theta$ even when it has no extension to $S$.
Write
\[
 Q(S,I,\theta)=H/[H,H]_\theta,\qquad
 [H,H]_\theta=\operatorname{span}_R
      \{AB-B\theta(A):A\in H_I,\ B\in H\}.
\]
Use brackets for images in this quotient and
call the orbits of $w\mapsto xw\theta(x)^{-1}$,
$x\in W_I$, the partial classes. Give the quotient
the filtration induced by the length of the standard
basis vectors.

Write $\,{}^I W^J$ for the shortest representatives
of $W_I\backslash W/W_J$. For $d\in{}^I W^J$ put
\[
 \begin{aligned}
 D_d&=J\cap d^{-1}I d,& G_d&=I\cap d Jd^{-1},\\
 \rho_d(s)&=d s d^{-1}\quad(s\in D_d),&
 \theta_d&=\theta\circ\rho_d:D_d\longrightarrow\theta(G_d).
 \end{aligned}
\]
The conjugation $\rho_d:D_d\to G_d$ preserves
parameters. By the double parabolic decomposition
\cite[Proposition~2.7 and Corollary~2.8]{BKPST},
$W_I\cap dW_Jd^{-1}=W_{G_d}$ and each element
of $W_I d W_J$ has a unique expression
\begin{equation}\label{eq:partcocform}
       w=x d y,\qquad x\in W_I^{G_d},\quad y\in W_J,
       \qquad \ell(w)=\ell(x)+\ell(d)+\ell(y).
\end{equation}
Here $W_I^{G_d}$ consists of the shortest
representatives for $W_I/W_{G_d}$.
For the intersection formula, write $g=xh$ with
$x\in W_I^{G_d}$ and $h\in W_{G_d}$. If $gd\in dW_J$,
then $xd\in dW_J$ as well. Both $xd$ and $d$ are right minimal,
so $x=1$.

\begin{theorem}[Recursion for partial cocenters]\label{th:partialcoc}
There is a filtered isomorphism
\begin{equation}\label{eq:partialcocsum}
   \bigoplus_{d\in{}^I W^J} Q(J,D_d,\theta_d)
       \ \longrightarrow\ Q(S,I,\theta),\qquad
   [B]_d\longmapsto[T_d B],
\end{equation}
where length in the $d$-summand is shifted up
by $\ell(d)$. On the element in~\eqref{eq:partcocform}
its inverse takes $[T_w]$ to $[T_y T_{\theta(x)}]_d$.

The partial classes $\mathcal O$ in $W_I d W_J$
correspond bijectively to the partial classes
$\mathcal O_d$ in $W_J$ for $(D_d,\theta_d)$ by
$w\mapsto y\theta(x)$. Write $\ell_{\min}$ for
the least length in a class. Then
\begin{equation}\label{eq:partialcocmin}
     \ell_{\min}(\mathcal O)
              =\ell(d)+\ell_{\min}(\mathcal O_d).
\end{equation}
An element~\eqref{eq:partcocform} is shortest in
$\mathcal O$ precisely when $y\theta(x)$ is
shortest in $\mathcal O_d$ and
$\ell(y\theta(x))=\ell(y)+\ell(x)$.

For systems of arbitrary rank, all shortest elements
of a partial class give
the same image of the standard basis vector.
These images, one per class, form an $R$-basis
of $Q(S,I,\theta)$. An element of length $n$
which is not shortest in its class expands on
classes of least length strictly less than $n$.
\end{theorem}
\begin{proof}
The standard span of each double coset is an
$(H_I,H_J)$-bimodule. The relations defining
the quotient split over these spans. For the
summand of $d$, multiplication gives an isomorphism
\[
 H_I\otimes_{H_{D_d}} H_J
       \longrightarrow H_I T_d H_J,\qquad
 A\otimes B\longmapsto A T_d B ,
\]
where $H_{D_d}$ acts on the first factor on the
right via $\rho_d$. Indeed $\rho_d(U)T_d=T_d U$
by length additivity on simple generators. The
basis $T_x\otimes T_y$ indexed by~\eqref{eq:partcocform}
maps to the standard basis of the summand.

The map $A\otimes B\mapsto[B\theta(A)]_d$ respects
balancing. For $U\in H_{D_d}$ the two images are
\[
  [B\theta(A)\theta_d(U)]_d
                  =[U B\theta(A)]_d .
\]
It kills the partial commutators by associativity.
Conversely $[B]_d\mapsto[T_d B]$ is well defined
because $[T_d U B]=[\rho_d(U)T_d B]=[T_d B\theta_d(U)]$.
The maps are inverse since $[A T_d B]=[T_d B\theta(A)]$.
The direct map adds $\ell(d)$ to lengths of
representatives. The inverse respects the shifted
filtration by~\eqref{eq:partcocform} and the
simple multiplication rule.

For the group calculation, $x d y$ is in the
partial class of $d y\theta(x)$. Two elements
$d r,d r'$ with $r,r'\in W_J$ lie in one such
class exactly when $d r'=g d r\theta(g)^{-1}$
for some $g\in W_I$. Necessarily
$g\in W_I\cap d W_J d^{-1}$, so $g=\rho_d(h)$
for $h\in W_{D_d}$. The equation becomes
$r'=h r\theta_d(h)^{-1}$. This proves the
bijection. Now use
\[
 \ell(x d y)\ \ge\ \ell(d)+\ell(y\theta(x))
         \ \ge\ \ell(d)+\ell_{\min}(\mathcal O_d).
\]
The last bound is attained at $d r$ for any
shortest $r$ in $\mathcal O_d$, giving both
length assertions.

Suppose first that $S$ is finite. If $J=S$,
also $I=S$ and Theorem~\ref{th:cocbasis} applies.
The strict length assertion in this case follows
from the same reduction. At the first strict
decrease from an element $v$ to $s v\theta(s)$,
one has
\[
     [T_v]=a_s[T_{s v}]+b_s[T_{s v\theta(s)}],
\]
and earlier steps at equal length preserve the
image of the standard vector in the quotient.
Otherwise induct on rank using~\eqref{eq:partialcocsum}.
For a shortest $w$ its image under the inverse
is $[T_{y\theta(x)}]_d$ by length additivity.
The basis assertion now follows from the bijection.
If $y\theta(x)$ fails additivity, every term of
$T_yT_{\theta(x)}$ has length less than
$\ell(y)+\ell(x)$, since only an increasing step
at every letter could give equality. If length
adds but $w$ is not shortest, use induction in
the $d$-summand and~\eqref{eq:partialcocmin}.

For arbitrary rank, every proposed finite relation
and its expression by partial commutators are
contained in a finite-rank standard parabolic
with a restricted twist $I_0\to\theta(I_0)$,
taking $I_0$ to contain the supports of the
finitely many first factors. Global shortest
representatives remain shortest there, and
distinct global classes remain distinct. This
gives independence. To compare two shortest
representatives include a conjugating element
in $W_{I_0}$. For an element which is not shortest,
include a conjugation decreasing its length and
apply the strict length assertion in that finite
system, followed by induction on length in $W$.
\end{proof}

In particular, write $f_{w,\mathcal O}$ for the
coordinate at the basis vector of $\mathcal O$.
For~\eqref{eq:partcocform} this coordinate is zero
on classes in other double cosets, and otherwise
\begin{equation}\label{eq:partcocpoly}
  f_{w,\mathcal O}=
     \sum_{z\in W_J} p_{y,\theta(x),z}
                    f^{(d)}_{z,\mathcal O_d},
\end{equation}
where $T_r T_s=\sum_z p_{r,s,z}T_z$ in $H_J$ and
the superscript denotes the smaller problem.
In finite rank this computes partial class
polynomials by ordinary products and full twisted
class polynomials. In universal parameters the
coefficients belong to $\mathbb N[a_s,b_s:s\in S]$,
with the parameter identifications imposed by the
simple classes and the twist. Indeed the two
multiplication terms and the displayed reduction
use only sums and products of those parameters.

\begin{example}\label{ex:partialcoc}
Let $S=\{s,t,u\}$ with $m_{st}=\infty$,
$m_{su}=3$ and $m_{tu}=4$. Take equal parameters
$a,b$ and $\theta:\{s\}\to\{t\}$ with
$\theta(s)=t$. The left parabolic is generated by $s$ and the
right one by $t$. The diagram displays all three exponents.
\[
\begin{tikzpicture}[baseline=(u.base),every node/.style={font=\small}]
\node (s) at (-1,0) {$s$};
\node (t) at (1,0) {$t$};
\node (u) at (0,1.1) {$u$};
\draw (s) -- node[left] {$3$} (u);
\draw (t) -- node[right] {$4$} (u);
\draw (s) -- node[below] {$\infty$} (t);
\end{tikzpicture}
\]
The two finite labels preclude an extension to a diagram automorphism. For
$d=u$ one has $D_d=\varnothing$. The summand
has basis $[T_u],[T_{ut}]$, and its four
standard vectors have images
\[
\begin{array}{c|cccc}
 w &u&su&ut&sut\\ \hline
 [T_w]&[T_u]&[T_{ut}]&[T_{ut}]&a[T_{ut}]+b[T_u].
\end{array}
\]
The equality of the two middle images and the
last expansion correspond to $T_t$ and $T_t^2$
in the algebra on $\{t\}$.
\end{example}

\begin{corollary}[Decomposition by the partial conjugation pieces]\label{cor:partcocclosed}
Suppose $S$ is finite. For $r\in W^J$ let
$K_r$ be the largest subset $K\subseteq J$
with $rKr^{-1}=\theta^{-1}(K)$, which exists
by taking unions. Define the parameter-preserving
automorphism $\sigma_r$ of $K_r$ by
$\sigma_r(s)=\theta(r s r^{-1})$. There is
a filtered isomorphism
\begin{equation}\label{eq:partcocclosed}
  \bigoplus_{r\in W^J}
     H_{K_r}/[H_{K_r},H_{K_r}]_{\sigma_r}
         \ \longrightarrow\ H/[H,H]_\theta,\qquad
                 [B]_r\longmapsto[T_r B],
\end{equation}
shifting lengths in the $r$-summand by $\ell(r)$.
It identifies the basis on the left with the
partial class basis on the right under the
group bijection of
\cite[\S2]{HeDouble}, \cite[Theorem~1.1]{FangHe},
using $\theta^{-1}$ for their twisting map. Thus
each full $\sigma_r$-twisted class in $W_{K_r}$
of least length $m$ gives a partial class of least
length $\ell(r)+m$ by $v\mapsto r v$.
\end{corollary}
\begin{proof}
With $\delta=\theta^{-1}$ their automorphism on $K_r$ is
$\operatorname{Ad}(r)^{-1}\delta=\sigma_r^{-1}$.
Their action $\sigma_r^{-1}(x)v x^{-1}$ becomes
$y v\sigma_r(y)^{-1}$ on setting $y=\sigma_r^{-1}(x)$.
We identify all the maps obtained by iterating
Theorem~\ref{th:partialcoc}. If $J=S$, take $r=1$
and the claim is immediate. Otherwise every
$r\in W^J$ is uniquely $x d$ with
$d\in{}^I W^J$ and $x\in W_I^{G_d}$ by
\cite[Corollary~2.8]{BKPST}. Equivalently, choose
$d$ and $u=\theta(x)\in W_J^{\theta(G_d)}$.
This last set indexes the summands arising by
induction in $Q(J,D_d,\theta_d)$.

Write $K'_u$ for the subset in the smaller problem.
Then
\[
                K_r=u K'_u u^{-1}=\theta_d^{-1}(K'_u).
\]
In fact, if $r K r^{-1}=\theta^{-1}(K)$ then
$d K d^{-1}\subseteq W_I$. Hence $K\subseteq D_d$
by the parabolic intersection formula. Its defining
equality becomes $u\theta_d(K)u^{-1}=K$. Conversely
every $A\subseteq\theta(G_d)$ with
$u A u^{-1}=\theta_d^{-1}(A)$ gives such a $K$
by $K=\theta_d^{-1}(A)$. Taking largest subsets
proves the formula. Conjugation by $u$ identifies
the smaller twist $s\mapsto\theta_d(u s u^{-1})$
on $K'_u$ with $\sigma_r$ on $K_r$.

Let $B'$ be the image of $B\in H_{K'_u}$ under
this last identification. Since $u$ is right
minimal for $\theta(G_d)$,
$T_u B=B'T_u$ by length additivity on the
generators. The composite in~\eqref{eq:partialcocsum}
is therefore
\[
          [T_d T_u B]=[T_d B'\theta(T_x)]
                 =[T_x T_d B']=[T_r B'] .
\]
The length shift is $\ell(d)+\ell(u)=\ell(r)$.
For the corresponding group maps, $d u v$ is
partially conjugate by $x$ to $r(u v u^{-1})$.
The length assertion now follows from
\eqref{eq:partialcocmin} by induction.
\end{proof}

\section{Twisted parabolic centralizers}\label{sub:twcentral}

We treat the twisted centralizer proposed in the final remark of
\cite[p.~13]{ChenCentral}. Keep the ring, parameters,
twist and partial classes of Section~\ref{sub:partialcoc},
allowing arbitrary rank. Put
\[
 Z_\theta(H_I)=\{z\in H:zA=\theta(A)z
                    \text{ for all }A\in H_I\}.
\]
Let $\mathscr F$ be the set of finite partial classes.
For $\mathcal O\in\mathscr F$ let $m(\mathcal O)$
be its greatest length and $\mathcal O_{\max}$
the elements of that length. Write $\tau$ for the
coefficient of $T_1$ and $b_w$ for the product of the
$b_s$ along a reduced word for $w$. This product is
independent of the word by the braid relations.

\begin{theorem}[Twisted centralizer basis]\label{th:twcentral}
For $z\in Z_\theta(H_I)$ the value $\tau(T_w z)$
is constant on each $\mathcal O_{\max}$. Evaluation
there gives an isomorphism
\[
               Z_\theta(H_I)\ \longrightarrow\
                   \bigoplus_{\mathcal O\in\mathscr F} R .
\]
The element $z_{\mathcal O}$ corresponding to the
unit vector at $\mathcal O$ satisfies
\begin{equation}\label{eq:twctop}
 z_{\mathcal O}=\sum_{w\in\mathcal O_{\max}}
                   b_w^{-1}T_{w^{-1}}
             +\sum_{\ell(u)<m(\mathcal O)} c_u T_u .
\end{equation}
The isomorphism commutes with arbitrary scalar
extension. At $a_s=0$, $b_s=1$ the basis specializes
to the sums of the inverses of all members of the
respective classes.
\end{theorem}

Call a functional $f:H\to R$ a partial trace if
$f(AB)=f(B\theta(A))$ for $A\in H_I$, $B\in H$.
Its support is the set of $w$ with $f(T_w)\ne0$.
The map $z\mapsto f_z$, $f_z(B)=\tau(Bz)$, identifies
$Z_\theta(H_I)$ with the finitely supported partial
traces. Indeed
\[
       \tau(T_w T_u)=b_w\delta_{w,u^{-1}},
       \qquad z=\sum_w b_w^{-1} f_z(T_w)T_{w^{-1}} .
\]
For the first equality give the standard basis the
diagonal pairing with entries $b_w$. Left multiplication
by each $T_s$ is self-adjoint by the multiplication
rule, and pairing with $T_1$ gives $\tau$. Thus $\tau$
is a trace, and the partial trace condition for $f_z$
is $\tau(B(zA-\theta(A)z))=0$ for all $B$.

We prove three assertions about these functionals.
\begin{enumerate}
\item[(i)] At the greatest length in the support
of a nonzero finitely supported partial trace,
its values are constant on the sets $\mathcal O_{\max}$
of that length and vanish off their union.
\item[(ii)] For each $\mathcal O\in\mathscr F$ there
is a finitely supported partial trace vanishing
above $m(\mathcal O)$ and equal to the indicator of
$\mathcal O_{\max}$ at that length.
\item[(iii)] Every finitely supported partial trace
is constant on $\mathcal O_{\max}$ for each
$\mathcal O\in\mathscr F$.
\end{enumerate}

\begin{lemma}\label{lem:twcdouble}
For $S$ finite and $I\ne S$, assertions (i)--(iii)
reduce to systems of smaller rank. For each double
coset the classes in Theorem~\ref{th:partialcoc}
satisfy
\[
        |\mathcal O|=[W_I:W_{G_d}]\,|\mathcal O_d|.
\]
\end{lemma}
\begin{proof}
Fix $d$ and write $G=G_d$, $D=D_d$. By
\eqref{eq:partcocform}, the members of $\mathcal O$
are indexed without repetition by
\[
 W_I^G\times\mathcal O_d\longrightarrow\mathcal O,
       \qquad (x,v)\longmapsto x d v\theta(x)^{-1}.
\]
By Theorem~\ref{th:partialcoc} the functional on the
double coset is specified by a partial trace $h$
for $(J,D,\theta_d)$, with
\[
         f(T_{x d y})=h(T_y T_{\theta(x)}).
\]
If $h\ne0$, for every $x$ some $y$ gives a nonzero
value since $T_{\theta(x)}$ is a unit. Thus an
infinite index allows neither a finite class nor
a nonzero finitely supported partial trace here.

Suppose the index is finite. Each infinite irreducible
component of $I$ lies in $G$ by \cite[Proposition~4.2]{DeodharRoots},
as used in \cite[proof of Proposition~2.4]{ParisComm}.
To see this directly, some positive
power of its Coxeter element belongs to $W_G$ by
finite index. That power has the entire component
as support by \cite[Theorem~1]{Speyer}. Let $F$ be
the union of the finite components of $I$. Then
\[
       x_0=w_F w_{F\cap G},\qquad q=\theta(x_0)
\]
are the longest representatives in $W_I^G$ and
$W_J^{\theta(G)}$, respectively. Each $x\in W_I^G$
is a suffix of $x_0$, since
$\ell(w_F w_{F\cap G}x^{-1})=
\ell(w_F)-\ell(x)-\ell(w_{F\cap G})$.
Conjugation by $q$ sends $\theta(G)$ to a simple
subset of $J$ by the longest element formula.
It is implemented on the parabolic algebra by $T_q$
since $\ell(qs)=\ell(q)+1$ for $s\in\theta(G)$.
Consequently
\[
    \psi=\operatorname{Ad}_q\circ\theta_d,\qquad
    g(B)=h(B T_q)
\]
define a parameter-preserving isomorphism
$\psi:D\to q\theta(G)q^{-1}\subseteq J$ and a partial trace for
$(J,D,\psi)$. The change from $h$ to $g$ is invertible.
The corresponding smaller class is
$\mathcal P=\mathcal O_d q^{-1}$. With
$r=q\theta(x)^{-1}$ we have
\begin{equation}\label{eq:twcrev}
 \ell(r)=\ell(x_0)-\ell(x),\qquad
 x d y\in\mathcal O\ \Longleftrightarrow\
 y r^{-1}\in\mathcal P,\qquad
 f(T_{x d y})=g(T_y T_r^{-1}).
\end{equation}
Indeed $q=r\cdot\theta(x)$ gives
$T_r^{-1}T_q=T_{\theta(x)}$. In particular $g(T_y)=f(T_{x_0 d y})$. Finite
support is equivalent on both sides. In the reverse
direction there are finitely many $x$, and the
product on the right changes $y$ by a subword of
a fixed reduced expression of $r^{-1}$.

Put $k=\ell(d)+\ell(x_0)$. The inequality
$\ell(y)\le \ell(y r^{-1})+\ell(r)$ gives
$m(\mathcal O)=k+m(\mathcal P)$ for finite classes,
with equality attained by taking $x=x_0$ and
$y\in\mathcal P_{\max}$. For any longest member
$x d y$ of $\mathcal O$ we have
$\ell(y r^{-1})=\ell(y)-\ell(r)$ and
$y r^{-1}\in\mathcal P_{\max}$. Each step is then
a descent, so $T_y T_r^{-1}=T_{y r^{-1}}$. This
proves (iii) from its smaller counterpart.

If $g$ vanishes above length $n$, then $f$ vanishes
above $k+n$ on this double coset. Indeed
\[
 T_v T_s^{-1}=
 \begin{cases}
      T_{vs},&\ell(vs)<\ell(v),\\
      b_s^{-1}(T_{vs}-a_s T_v),&\ell(vs)>\ell(v).
 \end{cases}
\]
At length $k+n$ only a descent at every step can
contribute, giving $g(T_{y r^{-1}})$ with
$\ell(y r^{-1})=n$. If $n$ is the greatest length
in the support of $g$, the bound is attained at
$x=x_0$. Thus (i) and (ii) transfer as well.
A finitely supported trace has only finitely many
nonzero double coset summands.
\end{proof}

\begin{lemma}\label{lem:twcsph}
Assertions (i)--(iii) hold for full twists in
finite Coxeter groups.
\end{lemma}
\begin{proof}
Write $w_0=w_S$ and $\psi=\operatorname{Ad}_{w_0}\circ\theta$.
Right multiplication by $T_{w_0}^{-1}$ identifies
the $\theta$-cocenter with the $\psi$-cocenter,
since $\theta(A)T_{w_0}^{-1}=T_{w_0}^{-1}\psi(A)$.
Use the generators $U_s=T_s^{-1}$ on the latter
side. They satisfy the braid relations and
$U_s^2=-a_s b_s^{-1} U_s+b_s^{-1}$, with standard
basis $U_w=T_{w^{-1}}^{-1}$, triangular with
invertible diagonal in the original basis. Since
$w_0=(w_0 w^{-1})\cdot w$,
\[
              T_w T_{w_0}^{-1}=U_{w w_0}.
\]
The map $w\mapsto w w_0$ identifies the classes
and reverses lengths. By Theorem~\ref{th:partialcoc}
applied in the $U$-basis, the images of longest
members of a class agree, one per class gives a
basis, and every other image expands on classes of
strictly greater maximum length. These statements
give (i)--(iii) by taking the dual basis. Compare
\cite[Lemma~5.8 and Proposition~5.9]{ChenCentral}.
\end{proof}

We need two elementary observations about simple
reflections. If $\ell(s w\theta(s))=\ell(w)$, then
\[
                 f(T_{s w\theta(s)})=f(T_w).
\]
Indeed, unless $s w=w\theta(s)$, the exchange
condition gives a descent on one side and an ascent
on the other. Move the descending letter across
the trace relation. If $\ell(s w\theta(s))=\ell(w)+2$,
the same relation gives
\begin{equation}\label{eq:twcstep}
        f(T_{s w\theta(s)})=b_s f(T_w)
                              +a_s f(T_{w\theta(s)}).
\end{equation}
Also, for $s$ outside a subset $K$ and
$v=t_1\cdots t_j\in W_K$ reduced, the formula
\begin{equation}\label{eq:twcroot}
       v\alpha_s-\alpha_s
         =\sum_{i=1}^j 2c_{s t_i}
            t_1\cdots t_{i-1}\alpha_{t_i}
\end{equation}
is a sum of nonnegative multiples of positive roots.
In particular, $v$ commutes with $s$ exactly when
each letter of $v$ does. In fact the coefficient of
$\alpha_s$ in $v\alpha_s$ is one, so commuting forces
$v\alpha_s=\alpha_s$.

\begin{lemma}\label{lem:twcnonmin}
Let $S$ be finite and irreducible with a proper
nonspherical subset. For a full twist the only
nonzero finitely supported traces are multiples
of $\tau$ for the identity twist. In particular
(i)--(iii) hold.
\end{lemma}
\begin{proof}
Take a proper irreducible nonspherical $I$.
Restrict the trace identity to first factors
in $H_I$, with $J=\theta(I)$. On any double coset
meeting the support, Lemma~\ref{lem:twcdouble} gives
$G_d=I$, whence $dJd^{-1}=I$ by cardinality.
Now~\eqref{eq:nonsph} gives $J=I$ and $d\in W_{I^\perp}$.
Compare \cite[Lemma~3.4]{ChenCentral} for the case of the same
parabolic on both sides.

Hence the entire support is in $W_K$, where
$K=I\cup I^\perp$ and $I^\perp$ consists of the
letters outside $I$ commuting with $I$. This is
a proper $\theta$-stable subset by irreducibility.
For $s\notin K$ and $w$ in the support, both
$s w$ and $w\theta(s)$ are longer than $w$.
Unless $s w=w\theta(s)$, the exchange condition
gives $\ell(s w\theta(s))=\ell(w)+2$. Both
$s w\theta(s)$ and $w\theta(s)$ then lie outside
$W_K$, contradicting \eqref{eq:twcstep}. Comparing
supports in $s w=w\theta(s)$ gives $s=\theta(s)$,
and \eqref{eq:twcroot} shows that $s$ commutes
with every letter of $w$. We may therefore replace
$K$ by the subset of $K$ commuting with its
complement. This strictly shrinks each nonempty
proper $K$. Thus a nonzero trace forces
$\theta=1$ and has support $\{1\}$. Applying the
same argument over the group algebra to indicators
of finite classes proves the class assertion as well.
\end{proof}

\begin{lemma}\label{lem:twcmin}
Suppose $W$ is infinite irreducible of finite rank
with all proper standard parabolics finite, and
$I=S$. Every element $w$ of greatest length in the
support of a finitely supported partial trace
belongs to a finite twisted class, all of whose
elements have that length.
\end{lemma}
\begin{proof}
We adapt the argument of
\cite[Theorem~4.5]{MarquisRaum} to $g=w\theta$.
For a chamber $C=c C_0$ let $n(C)$ be the gallery
distance to $g C$, which is $\ell(c^{-1}g c)$.
Let $\mathcal C$ be the chambers reachable from
$C_0$ along galleries of constant $n$. The
equal-length observation before
Lemma~\ref{lem:twcnonmin} gives the same nonzero
trace value on the corresponding twisted conjugates.
No neighbor of a chamber in $\mathcal C$ can
increase $n$, by \eqref{eq:twcstep} and maximality
of the support length.

The function $\delta(p)=d(p,gp)$ on the Davis
complex is convex. Choose $C\in\mathcal C$
maximizing $\delta(p_C)$ there. A maximum exists
since $\delta(p_C)=d(p_{C_0},c^{-1}g c\,p_{C_0})$
and only finitely many elements in $W\theta$
have the prescribed length. For each neighbor $D$
we claim $\delta(p_D)\le\delta(p_C)$, strictly if
$n(D)<n(C)$. Equality of gallery lengths puts $D$
in $\mathcal C$. In the other case $n(D)=n(C)-2$,
so a shortest gallery from $D$ to $gD$ extends to
a shortest one from $C$ to $gC$. The first and
last walls therefore give
\[
 d(p_C,gp_C)>d(p_D,gp_C)>d(p_D,gp_D).
\]
Indeed reflecting one endpoint across a separating
wall strictly decreases the distance. Break a
geodesic at its intersection with the wall and
reflect the first part. Equality would give a
geodesic meeting the wall with both endpoints
in the same open side, contrary to convexity
of that side.

By Section~\ref{sub:twcinput} the neighboring
barycenters have convex hull containing a
neighborhood of $p_C$. Convexity of $\delta$
rules out any strict decrease, since the segment
from such a neighbor through $p_C$ could be
extended a little inside that hull to give a
strict increase. Hence every neighbor belongs to
$\mathcal C$ and also attains the maximum.
Induction on gallery distance now gives all
chambers. All conjugates of $g$ by $W$ have the
same length and form a finite set.
\end{proof}

\begin{lemma}\label{lem:twcaff}
In the setting of Lemma~\ref{lem:twcmin},
assertions (i)--(iii) hold. In nonaffine type the
only possible finite class is $\{1\}$ for $\theta=1$.
In affine type the finite classes are precisely the
$W$-orbits of translations in $W\theta$.
\end{lemma}
\begin{proof}
The group algebra indicator of a finite class is
a finitely supported partial trace. Applying
Lemma~\ref{lem:twcmin} at its greatest length
shows that every finite class has constant length.
Thus the equal-length observation gives (iii),
and the lemma gives (i).

Suppose first that $W$ is nonaffine and that
$g=w\theta$ has finite $W$-orbit. For each $s\in S$
the element $g^{-1}s g s$ of $W$ also has finite
orbit, being the product of $g^{-1}$ and $s g s$. It is trivial by Section~\ref{sub:twcinput}.
Thus $w$ conjugates $\theta(s)$ to $s$ for every
$s$. The signs in $w\alpha_{\theta(s)}=\pm\alpha_s$
agree on adjacent vertices by the invariant form,
hence agree throughout. The negative sign would
make every simple reflection a descent, impossible
in an infinite group. The positive sign gives
$w=1$ and $\theta=1$. The trace $\tau$ gives (ii).

Now suppose $W$ is affine. For $g(v)=A v+\mu$,
conjugation by $t_\lambda$ adds $(1-A)\lambda$
to $\mu$. As $Q^\vee$ spans the apartment, a
finite orbit requires $A=1$. Conversely the orbit
of a translation is its finite $W_0$-orbit.
Suppose that $W\theta$ contains a translation.
The linear part of $\theta$ then belongs to $W_0$,
so
\[
      W\rtimes\langle\theta\rangle=X\rtimes W_0,
      \qquad Q^\vee\subseteq X\subseteq P^\vee ,
\]
where $X$ is the translation subgroup. The action
is faithful since $\theta$ stabilizes the alcove
and $W$ acts simply transitively on alcoves. The
second inclusion follows since every translation
preserves the walls. Conjugacy of simple reflections
in this extension preserves both parameters since
$\theta$ does.

Fix a finite class $\mathcal O$ and apply the
integral Bernstein theorem of Section~\ref{sub:twcinput}
to the orbit $\{(w\theta)^{-1}:w\in\mathcal O\}$.
The resulting central element in the crossed product
has the form $\theta^{-1}z$ with $z\in H$ and
\[
              z=\sum_{w\in\mathcal O} T_{w^{-1}}
                      +\text{terms of smaller length}.
\]
Commutation with $H$ gives $z B=\theta(B)z$.
The unit $b_w$ is constant on $\mathcal O$, since
at each simple conjugation preserving length the
word either stays fixed or moves one letter to
the other end with the same parameter. Dividing
$f_z$ by this unit gives (ii).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:twcentral}]
First let $S$ be finite. By induction on rank
and Lemma~\ref{lem:twcdouble} we need only full
twists. For a product of two $\theta$-stable
factors, classes are products and lengths add.
With a standard vector fixed in one factor, a
finitely supported trace is a finitely supported
trace in the other variable. Thus (iii) passes
to products. At a nonzero value of greatest total
length, each coordinate has greatest support length
in its slice, proving (i). Products of the traces
in (ii) give (ii) for the product.

We may therefore take a single orbit of irreducible
components. The spherical case is
Lemma~\ref{lem:twcsph}. If $\theta$ moves an infinite
component $I$, then $G_d=\varnothing$ for the pair
$I,\theta(I)$ for every $d$, since the two direct
factors are distinct. The index argument in
Lemma~\ref{lem:twcdouble} excludes both finite
classes and nonzero finitely supported traces.
The remaining cases follow from
Lemmas~\ref{lem:twcnonmin}--\ref{lem:twcaff}.

Allow now arbitrary rank. Any comparison of two
members of a class uses a conjugator supported
in a finite $I_0\subseteq I$. Restrict to the
finite-rank system containing their supports,
$I_0$ and $\theta(I_0)$, with first parabolic
$I_0$. This proves (iii). For a greatest-length
support element $w$, the same restriction and (i)
show that its entire class has length bounded by
$\ell(w)$ and all members of that length have the
same nonzero value. There are only finitely many
such members.

Consider any class of bounded lengths with only
finitely many longest members. Let $F$ be the
union of their supports. For $s\in I\setminus F$
one has $\theta(s)\notin F$. Otherwise for a longest
member $u$ the word $s u\theta(s)$ would be at
least as long as $u$ and would contain $s$ in its
support, which is impossible. The same argument
on the right gives $\theta(I\cap F)=J\cap F$.
The exchange condition now forces
$s u=u\theta(s)$ for every such $s,u$. It follows
that $\theta(s)=s$ and $s$ commutes with all of
$F$ by \eqref{eq:twcroot}. Hence the class lies
in $W_F$ and is generated there by $W_{I\cap F}$.
Bounded length in finite rank makes it finite,
which completes (i).

For a finite class take this same $F$. Extend the
trace of (ii) on $H_F$ by zero outside $W_F$.
For $s\in I\cap F$ the simple multiplication rules
preserve the complement. For $s\in I\setminus F$,
the products $T_s T_y$ and $T_y T_s$ can contribute
only when $y=s v=v s$ for $v\in W_F$, in which case
both have component $b_s T_v$ in $H_F$. This proves
the trace identity on generators, hence (ii).

Finally, (iii) defines the evaluation map, and
(i) makes it injective. The traces of (ii) have
the required unit coordinates at their greatest
length. Subtracting already normalized traces at
smaller lengths gives the unit vectors by induction,
with only finitely many subtractions since the
supports are finite. This proves surjectivity and
\eqref{eq:twctop}. Uniqueness of these normalized
vectors proves compatibility with change of scalars.
In the group algebra the class indicators give the
specified coordinates, proving the last assertion.
\end{proof}

\begin{example}\label{ex:twcentral}
For the infinite dihedral group on $s,t$ and the
identity twist, $\mathcal O=\{st,ts\}$ is finite.
The basis element is
\[
      z_{\mathcal O}=(b_s b_t)^{-1}
      (T_{st}+T_{ts}-a_t T_s-a_s T_t).
\]
Both commutators with the simple generators vanish
by the quadratic relations. The terms of length one
lie in infinite classes. For nonzero linear parameters these corrections occur even though
the translations in $\mathcal O$ have equal length.
For instance
$[T_s,T_{st}+T_{ts}]=a_s(T_{st}-T_{ts})$.

For the twist $\theta(s)=t$, $\theta(t)=s$ with
common parameters $a,b$, the class $\{s,t\}$ is
finite and its basis element is
$b^{-1}(T_s+T_t-a)$. Indeed right multiplication by
$T_s$ interchanges with left multiplication by $T_t$,
and conversely. The class of $1$ is infinite since
the elements $(st)^j\theta((st)^j)^{-1}=(st)^{2j}$
are distinct.
\end{example}

\begin{example}\label{ex:twcpartial}
Return to the twist of Example~\ref{ex:partialcoc}.
In the double coset of $u$ the two classes are
$\mathcal O=\{u,sut\}$ and $\mathcal P=\{su,ut\}$.
The table there gives
\[
      z_{\mathcal O}=b^{-2}T_u+b^{-3}T_{tus},
      \qquad
      z_{\mathcal P}=b^{-2}(T_{us}+T_{tu}-aT_u).
\]
Indeed $f_{z_{\mathcal P}}(T_{ut})=1$ and
$f_{z_{\mathcal P}}(T_{sut})=0$ force
$f_{z_{\mathcal P}}(T_u)=-a/b$. Thus even for a
finite parabolic the normalization at the longest
members can introduce terms from another class.
The factors $b^{-1}$ also explain why at $b=0$ one needs
different coordinates on the centralizer.
\end{example}

We use $C^\perp$ in the entire simple system $S$, including when
$C$ is a component of the smaller system $I$.
\begin{corollary}[Finite partial classes]\label{cor:twcclass}
Let $C$ range over the irreducible components of
$I$. The partial class of $w$ is finite if and
only if the following conditions hold.
\begin{enumerate}
\item Except for finitely many components,
$\theta$ fixes $C$ pointwise and $w$ commutes
with $W_C$.
\item For each nonspherical $C$ one has
$\theta(C)=C$ and $w=u_Cv_C$ with $u_C\in W_C$,
$v_C\in W_{C^\perp}$. If $C$ is affine,
$u_C(\theta|_C)$ must act as a translation.
Otherwise $u_C=1$ and $\theta|_C=1$.
\end{enumerate}
Here affine components have finite rank. For
$R\ne0$, the twisted centralizer is nonzero
exactly when $\theta$ moves only finitely many
letters of $I$, preserves each nonspherical
component individually, acts trivially on the
nonaffine nonspherical ones, and on each affine
component induces an alcove symmetry in
$P^\vee/Q^\vee$.
\end{corollary}
\begin{proof}
Take $F$ as in the arbitrary-rank part of the proof
of Theorem~\ref{th:twcentral}. Every component
meeting $F$ lies in $F$ since the remaining letters
of $I$ commute with $F$. This gives the first
condition and treats all infinite-rank components.

For a nonspherical $C\subseteq F$, restrict the
action to $W_C$ in the finite-rank system on $F$.
The index formula of Lemma~\ref{lem:twcdouble} for
the pair $C,\theta(C)$ forces $G_d=C$. When $C=F$ this is immediate.
As $d\theta(C)d^{-1}=C$ by cardinality,
\eqref{eq:nonsph} gives $\theta(C)=C$ and $d\in W_{C^\perp}$.
Thus $w$ has the displayed factorization.
The orbit under $W_C$
is the full twisted orbit of $u_C$ times $v_C$,
so Lemmas~\ref{lem:twcnonmin} and~\ref{lem:twcaff}
apply. This recovers the cases in
\cite[Theorem~A]{ChenCentral} for the identity
twist.

Conversely the component actions commute, each
has finite orbit at $w$, and all but finitely many
fix it. Hence the whole orbit is finite. Finally
$W_C(\theta|_C)$ contains a translation precisely
when the alcove symmetry belongs to the stabilizer
of the fundamental alcove in $P^\vee\rtimes W_0$.
This stabilizer maps isomorphically to
$P^\vee/Q^\vee$ because $W_C$ acts simply
transitively on alcoves. If the conditions on
$\theta$ hold, choose the required $u_C$ on the
finitely many affine components with nontrivial
twist and take their product. The two conditions
give a finite class, so Theorem~\ref{th:twcentral}
gives the last assertion.
\end{proof}

For an infinite-rank example let the generators $s_i$, $i\in\Z$,
commute pairwise and put $\theta(s_i)=s_{i+1}$. Take common
parameters with $b$ a unit and $R\ne0$. Every finite restriction
$I\to\theta(I)$ inside $W_{I\cup\theta(I)}$ has a nonzero
twisted centralizer. Globally each orbit of $w$ contains the
infinitely many $s_i s_{i+1}w$, so the twisted centralizer is
zero. The twisted cocenter is free on $[1]$ and
$[T_{s_0}]$. Indeed the products $s_i s_{i+1}$ generate the
subgroup of words of even length.

\subsection{Both ends of a partial class}\label{sub:twextrema}

The double coset calculation also gives a group
theorem for twists between two different parabolics.
It extends the untwisted conclusions of
\cite[Theorem~B and Corollary~5.6]{ChenCentral} and
\cite[Theorem~C]{MarquisRaum}. For the affine
case of the increasing sequence compare
\cite[Main Theorem]{RostamiIncrease}.
For reductions toward minimal length see
\cite[Proposition~3.4, Lemma~4.4 and Corollary~4.5]{HeDouble},
\cite[Theorem~1.4 and \S1.5]{FangHe}.
For the two Bruhat order criteria in finite type
see \cite[Corollary~1.3 and Theorem~1.4]{HeZeroCenter}.

Keep the partial classes for $\theta:I\to J$.
A simple step sends $w$ to $s w\theta(s)$ for
$s\in I$. For $\varepsilon\in\{1,-1\}$, a strong
step of sign $\varepsilon$ sends $w$ to an element
of the same length $w'=z w\theta(z)^{-1}$, $z\in W_I$,
with
\[
 \ell(z w)=\ell(w)+\varepsilon\ell(z)
 \quad\text{or}\quad
 \ell(w\theta(z)^{-1})=\ell(w)+\varepsilon\ell(z).
\]
A simple step preserving length and changing the
element has both signs by exchange.

\begin{lemma}[Transport of Bruhat comparisons]\label{lem:twtransport}
Let $s\in I$ and let $v=sw\theta(s)$ have the same length as $w$.
If $u<v$, some $u'\in\{u,su\theta(s)\}$ satisfies
$u'<w$ and $\ell(u')\le\ell(u)$. If $u>v$, some $u'$ in the same
pair satisfies $u'>w$ and $\ell(u')\ge\ell(u)$.
The elements $u$ and $v$ may belong to different partial classes.
\end{lemma}
\begin{proof}
Write $t=\theta(s)$. We may suppose $v\ne w$. Up to inversion
and interchange of the two sides, exchange gives
$w=s\cdot a$ and $v=a\cdot t$. Then $sv=wt$ is longer than $v$.
Indeed, if left multiplication by $s$ shortened $a\cdot t$, exchange
would delete the final $t$ since $sa>a$, giving $sv=a$ and $v=w$.
By the lifting property \cite[Proposition~2.2.7]{BjBr},
if $u<v$ and $ut>u$, then $u\le a<w$. If $ut<u$, we have
$ut\le a$ and $sut\le w$, with $\ell(sut)\le\ell(u)$.
For $u>v$ and $su<u$, lifting gives $w\le sv\le u$.
If $su>u$, then $wt=sv\le su$. When $sut<su$, remove the
common right descent $t$ to obtain $w\le sut$. When $sut>su$,
we have $w<wt\le su<sut$. In either case $\ell(sut)\ge\ell(u)$.
The length inequalities make the desired comparisons strict.
\end{proof}
\begin{theorem}\label{th:twextrema}
For Coxeter systems of arbitrary rank and a partial
class $\mathcal O$ the following hold.
\begin{enumerate}
\item Every member reaches a shortest member by
length-nonincreasing simple steps. The shortest
members are connected by strong steps of sign $1$.
\item If $\mathcal O$ is finite, every member
reaches a longest member by length-nondecreasing
simple steps. The longest members are connected
by strong steps of sign $-1$.
\item If $\mathcal O$ is infinite, every member
starts a sequence of simple steps with nondecreasing
length tending to infinity.
\item The minimal elements of $\mathcal O$ in
Bruhat order are precisely its shortest members.
The maximal elements are precisely its longest
members, so there are none for an infinite class.
\end{enumerate}
In particular, for finite $\mathcal O$ the images
of $T_w$, $w\in\mathcal O_{\max}$, coincide in the
partial cocenter.
\end{theorem}
\begin{proof}
First take $S$ finite. For the increasing direction
it suffices to prove that a member from which no
length-nondecreasing sequence gives a strict increase
is longest in a finite class. Otherwise we can repeat
strict improvements.

Proceed by induction on rank. Suppose $I\ne S$
and write $w=x d y$ as in \eqref{eq:partcocform}.
Whenever $s x\in W_I^{G_d}$ the simple step replaces
$(x,y)$ by $(s x,y\theta(s))$. Thus removing initial
letters of $x$ gives nonincreasing length until
$x=1$. In the increasing direction, if the index
$[W_I:W_{G_d}]$ is finite, prepend letters to reach
$x_0$ as in Lemma~\ref{lem:twcdouble}. This gives
nondecreasing length since $x$ is a suffix of $x_0$
and all its intermediate suffixes belong to
$W_I^{G_d}$.

If the index is infinite, every $x\in W_I^{G_d}$
has a left ascent $s$ with $s x\in W_I^{G_d}$.
Otherwise, by parabolic exchange, $x^{-1}$ takes
each simple root of $I$ either to a negative root
or to a simple root of $G_d$. Hence every positive
root of $I$ whose image is positive has that image
supported on $G_d$, by considering coordinates off
$G_d$. Thus $x$ takes every positive root of $I$
outside the subsystem of $G_d$ to a negative root.
There can be only finitely many such roots.
But they contain all the roots made negative by
any $v\in W_I^{G_d}$, bounding $\ell(v)$ in finite
rank, a contradiction. Repeated ascents now give
unbounded length since the length of the first
factor tends to infinity.

At either endpoint $p=d$ or $p=x_0 d$, the elements
in the corresponding slice are $p u$, $u\in W_J$.
The smaller twists are respectively $\theta_d$ and
$\psi$ of Lemma~\ref{lem:twcdouble}. In both cases
$z\mapsto p z p^{-1}$ maps $D_d$ to simple generators
in $I$, and the smaller twist is
$z\mapsto\theta(p z p^{-1})$. Thus simple steps
and strong steps of either sign lift to this slice
with conjugator $p z p^{-1}$. Indeed
$\ell(p v)=\ell(p)+\ell(v)$ for all $v\in W_J$.
The class and length formulas of
Theorem~\ref{th:partialcoc} and
Lemma~\ref{lem:twcdouble} now give the assertions by
induction. In particular all preliminary steps from
an extremal member to its slice preserve length.

For a full twist the decreasing assertion follows
from the proof of Lemma~\ref{lem:twistedspan}.
Before reaching minimal length only nonincreasing
simple steps are needed, since in the final spherical
residue the finite reduction uses strong steps only
after attaining the minimum. In the finite order
case the projection from the dihedral product
preserves this property. For finite $W$ the
increasing assertion follows by right multiplication
by $w_S$ as in Lemma~\ref{lem:twcsph}. This reverses
lengths and changes the signs of strong steps.

For the remaining increasing assertion, products
of $\theta$-stable factors can be treated one at a
time. An infinite component moved by $\theta$ gives
the infinite-index case above by restricting the
first parabolic to this component. Suppose $W$ is
infinite irreducible and $w$ admits no strict
increase by nondecreasing steps. If $I$ is a
proper irreducible nonspherical subset, apply the
proper-parabolic case to $I$ and $\theta(I)$.
The restricted class is finite. Hence $G_d=I$,
and the proof of Lemma~\ref{lem:twcnonmin} gives
$I=\theta(I)$ and $w\in W_{I\cup I^\perp}$.
The shrinking argument there applies to $w$ alone,
since a length increase by two is excluded. Thus
$\theta=1$ and $w=1$. When every proper standard
parabolic is finite, the chamber argument in
Lemma~\ref{lem:twcmin} applies directly. Its only
use of the trace was to exclude an increase after
steps of constant length. All members therefore
have the same length and are connected by simple
steps of constant length.

For arbitrary rank a bounded class is finite.
Indeed let $w$ be a longest member, $A$ its support
and $M=\{s\in I:\theta(s)\ne s\}$. If both $s$ and
$\theta(s)$ lie outside $A$, maximality gives
$s w=w\theta(s)$, so $s=\theta(s)$ and $s$ commutes
with $A$. Hence $M\subseteq A\cup\theta^{-1}(A\cap J)$
is finite. Put $F=A\cup M\cup\theta(M)$. Each
$t\in I\setminus F$ is fixed by $\theta$ and
commutes with all of $F$. Indeed for each $s\in M$
one of $s,\theta(s)$ is in $A$ and
$m_{ts}=m_{t,\theta(s)}$. Thus the class lies in
$W_F$ and boundedness makes it finite.
To improve the length of any nonextremal member,
restrict to a finite system containing its support,
a conjugator giving an improvement and the images
of the conjugating letters. The finite-rank result
gives the required monotone steps. To connect two
extremal members use a finite system containing
a conjugator between them in the same way.

\roomfor{3}
A strict change of length in a simple step is a strict Bruhat
comparison by the subword criterion. If $w$ is not shortest, take
the first strict decrease in a nonincreasing sequence. Apply
Lemma~\ref{lem:twtransport} backwards through the preceding
equal-length steps. This gives an element below $w$ in its
partial class. The upper comparison works for every element
admitting a strict increase after steps of constant length.
This includes every element of an infinite class.
The converse statements follow from strictness of length on
strict Bruhat comparisons.
Finally a strong step of sign $-1$ moves a length-additive factor
from one end to the other with the twist applied, giving equality
in the partial cocenter.
\end{proof}

For the untwisted maximal class functions compare
\cite[\S5.3 and Theorem~5.11]{ChenCentral}. Here we normalize on
the coefficients of $T_{w^{-1}}$ at longest members and show
that the resulting polynomials are defined before inverting
the $b_s$.
\begin{corollary}[Integral centralizer basis]\label{cor:twcintegral}
Take independent parameters $a_s,b_s$ subject to
the conjugacy and twist identifications. For a finite
partial class $\mathcal O$ let $b_{\mathcal O}=b_u$
for any $u\in\mathcal O_{\max}$. Write
\[
       Z_{\mathcal O}=b_{\mathcal O}z_{\mathcal O}
          =\sum_w g_{\mathcal O}(w) T_{w^{-1}} .
\]
Then $g_{\mathcal O}(w)\in\mathbb N[-a_s,b_s:s\in S]$
is homogeneous of degree $m(\mathcal O)-\ell(w)$
for $\deg a_s=1$, $\deg b_s=2$. It vanishes unless
$w\le u$ for some $u\in\mathcal O_{\max}$. These
$Z_{\mathcal O}$ specialize to a basis of the twisted
centralizer over every commutative ring with identity
in which the $b_s$ are non-zero-divisors.
\end{corollary}
\begin{proof}
Start over the polynomial ring with the $b_s$
inverted. The strong steps of sign $-1$ in
Theorem~\ref{th:twextrema} preserve $b_u$ by length
additivity, so $b_{\mathcal O}$ is well defined.
Put $g=g_{\mathcal O}$ and $m=m(\mathcal O)$. Then
$g(w)=b_{\mathcal O} b_w^{-1}\tau(T_w z_{\mathcal O})$.
At all longest members of finite classes these
values are the prescribed zeros and ones. Above
length $m$ they vanish. Simple steps preserving
length preserve $g$. For $t=\theta(s)$ and
$\ell(s v t)=\ell(v)+2$, \eqref{eq:twcstep} gives
\[
                  g(v)=b_s g(s v t)-a_s g(v t).
\]
By Theorem~\ref{th:twextrema}, from any remaining
$w$ one reaches such a $v$ by steps preserving
length. Descending induction proves the polynomial
and degree assertions. If $g(v)\ne0$, at least one
of $s v t,v t$ has nonzero coefficient, so induction
gives $v<u$ for a longest $u$ of $\mathcal O$.
Lemma~\ref{lem:twtransport} transports this comparison back
through each preceding step. The upper witness stays in
$\mathcal O$ and cannot get shorter, so it stays in
$\mathcal O_{\max}$.

The standard span over the polynomial ring embeds
in its localization and is closed under multiplication
by the simple generators. Hence the centralizer
identities already hold over the polynomial ring.
After specialization with all $b_s$ non-zero-divisors,
embed the algebra in its localization again. There
the result follows from Theorem~\ref{th:twcentral}.
The coordinate of any element of the centralizer at
$Z_{\mathcal O}$ is its coefficient at $T_{u^{-1}}$
for $u\in\mathcal O_{\max}$, so it belongs to the
original ring. This proves the assertion before
localization.
\end{proof}

\section{Class polynomials and singular parameters}
\label{sub:singular}

We now allow arbitrary $b_s$. The standard algebra is
defined by specialization from the polynomial ring on
the two families of parameters, subject to the conjugacy
and twist identifications. Indeed its standard span embeds
in the algebra with the $b_s$ inverted and is closed
under the generator products. Keep the partial twist
$\theta:I\to J$ of Section~\ref{sub:partialcoc}. For
$w\in W$ denote its image in the partial cocenter by
$[T_w]$. In each partial class $\mathcal O$ choose a
shortest element $u_{\mathcal O}$.

Throughout this section a nonnegative or homogeneous coefficient
refers to the polynomial in the universal parameters, before
evaluation in $R$. No order on $R$ is assumed.
\begin{proposition}\label{prop:singtorsion}
Over any commutative coefficient ring the partial
cocenter is the direct sum of a free module on
$[T_{u_{\mathcal O}}]$ and the submodule generated by
\[
           [T_w]-[T_{u_{\mathcal O}}],\qquad
           w\in\mathcal O,\quad\ell(w)=\ell(u_{\mathcal O}).
\]
Each of the latter generators is killed by the product
of the $b_z$ along any chain of strong steps of positive
sign from $w$ to $u_{\mathcal O}$, with $z$ the
conjugator of a step. Simple steps preserving length
require no factor. In the indicated free summand
the coefficient of $[T_{u_{\mathcal O}}]$ in $[T_x]$
is a specialization of a polynomial in
$\mathbb N[a_s,b_s:s\in S]$ homogeneous of degree
$\ell(x)-\ell(u_{\mathcal O})$ for parameter degrees
one and two. A nonzero coefficient requires $u\le x$
for some shortest $u\in\mathcal O$.
\end{proposition}
\begin{proof}
For $t=\theta(s)$, a simple step preserving length
gives equality in the quotient by moving a descending
letter. A strictly decreasing step gives
\begin{equation}\label{eq:singrecur}
        [T_{s\cdot y\cdot t}]=a_s[T_{y t}]+b_s[T_y].
\end{equation}
The dots indicate length additivity. By
Theorem~\ref{th:twextrema} the images of all shortest
elements therefore span. In the universal polynomial
ring apply this recursion and identify all shortest
members of each class. After inversion of the $b_s$
this gives the class coordinates of
Theorem~\ref{th:partialcoc}. Thus the coordinates
are independent of all choices and kill every defining
relation already over the polynomial ring. They
specialize to the required retraction. The recurrence
gives homogeneity. Bruhat support follows by the
subword criterion at a decrease and Lemma~\ref{lem:twtransport}
at equal length. A shortest lower witness stays shortest in its
partial class.

For a strong step $w'=z w\theta(z)^{-1}$ with
$\ell(zw)=\ell(z)+\ell(w)$ use
$T_z T_w=T_{w'}T_{\theta(z)}$. If $z=s_1\cdots s_r$
is reduced, the element
$D_z=(T_{s_r}-a_{s_r})\cdots(T_{s_1}-a_{s_1})$
satisfies $D_z T_z=T_zD_z=b_z$. Multiply the identity
on the left by $D_z$ and move it across the quotient.
This gives $b_z[T_w]=b_z[T_{w'}]$. For additivity
on the right reverse the step and use $z^{-1}$.
Multiplication along the chain proves the assertion.
\end{proof}

For the next theorem a cyclic class is taken under the
length-preserving simple steps of the partial twist.
Write $\mathscr M$ for the cyclic classes of shortest
members, and $\mathscr N$ for the cyclic classes of
longest members of finite partial classes. Put
$A_w=\prod_{s\text{ in a reduced word of } w}(-a_s)$,
with multiplicities. For $\Sigma\in\mathscr N$ let
$A_\Sigma=A_u$ for $u\in\Sigma$. When $w\le u$, the
notation $A_\Sigma/A_w$ means cancellation in the
universal monomials before evaluation. The subword
criterion and the braid relations make this a well-defined
polynomial even at zero parameters.

\begin{theorem}[Zero constant terms]\label{th:singzero}
Suppose $b_s=0$ for all $s$. In arbitrary rank the
following are bases over the coefficient ring.
\begin{enumerate}
\item The partial cocenter has basis $[T_u]$, one
$u$ from each $\Sigma\in\mathscr M$.
\item The twisted centralizer has basis
\begin{equation}\label{eq:singbasis}
       Z^0_\Sigma=
         \sum_{\substack{w\le u\ \mathrm{for\ some}\\ u\in\Sigma}}
                 (A_\Sigma/A_w)\,T_{w^{-1}},
                          \qquad\Sigma\in\mathscr N .
\end{equation}
\end{enumerate}
Both bases commute with arbitrary scalar extension.
\end{theorem}

For the full twist in finite type and $a_s=-1$ these
are the bases of He
\cite[Theorems~4.4 and~5.5]{HeZeroCenter},
with inversion for the convention on the centralizer.
In affine Weyl type with $I=S$, $\theta=1$ and $a_s=-1$,
part {\rm(1)} is the case of trivial length-zero subgroup in
\cite[Theorem~0.1]{HeNieZero}. For the affine center in this
specialization compare \cite[\S4.2]{HeZeroCenter}.
The proof below uses incidence in Bruhat order for
both bases. At $a_s=0$ as well it gives the corresponding
nilCoxeter statements, with only the top terms left
in~\eqref{eq:singbasis}.

\begin{proof}
For (1), spanning follows from~\eqref{eq:singrecur}
and equality under cyclic steps. In the universal ring
it suffices for independence to pass to its fraction
field. There one can divide $T_s$ by $a_s$, giving
idempotent generators $U_s$. Write $U_w$ for their
products along reduced expressions. For $\Sigma\in
\mathscr M$ define
\[
      f_\Sigma(U_x)=
       \begin{cases}
        1&\text{if some }u\in\Sigma\text{ satisfies }u\le x,\\
        0&\text{otherwise}.
       \end{cases}
\]
Then $f_\Sigma(U_sU_x)=f_\Sigma(U_xU_t)$ for
$t=\theta(s)$. Indeed, if a shortest witness $u$
on the left is not below $x$, we have $s x>x$ and
$u=s\cdot v$ with $v\le x$. Minimality gives
$\ell(vt)=\ell(u)$, so $v t\in\Sigma$ witnesses the
right side by the subword criterion and lifting.
The converse uses the same argument on the right.
This proves the partial trace relation by iteration.
On shortest representatives of any one length these
functionals give the identity matrix and they vanish
on shorter elements. Testing the greatest length in
a finite relation gives independence. The universal
basis specializes to every ring because the quotient
is a cokernel.

For (2) write $z=\sum_w g(w)T_{w^{-1}}$ with finite
support. Comparing coefficients of $T_{y^{-1}}$ in
$zT_s=T_t z$ gives exactly
\begin{equation}\label{eq:singaction}
 {\bf1}_{sy<y}\big(g(sy)+a_s g(y)\big)
       ={\bf1}_{yt<y}\big(g(yt)+a_s g(y)\big).
\end{equation}
With both descents this is equality on a cyclic
step, and every nontrivial cyclic step occurs in
this way by exchange. With just the left descent
it is $g(sy)=-a_sg(y)$, and likewise on the right.
Thus an index of greatest support length cannot
admit a strict increase after steps preserving
length. Indeed for $\ell(svt)=\ell(v)+2$ apply
the one-descent equation at $y=sv$.
Theorem~\ref{th:twextrema} puts every top index
in $\mathscr N$, with constant coefficient on its
cyclic class.

Each Bruhat interval below a longest member is finite.
For a cyclic step the upper comparison of
Lemma~\ref{lem:twtransport} keeps a longest witness in its
cyclic class. Hence the union of intervals in~\eqref{eq:singbasis}
is stable under such steps. Suppose $sy<y$ and $yt>y$.
If $sy\le u\in\Sigma$, then $y\le u$ when $su<u$,
by lifting. If $su>u$, then $y\le su$ and
$sut<su$ by maximality. Lifting on the right gives
$y\le sut\in\Sigma$. Conversely a witness for $y$
works for $sy$. This proves the one-descent equation
for~\eqref{eq:singbasis} by cancellation of monomials,
and the other side is identical. The two-descent
equation holds since cyclic steps preserve $A_w$.
Thus all the displayed elements belong to the
centralizer. Their disjoint top sets with coefficient
one give independence and allow subtraction at the
greatest support length. Induction proves spanning
over every ring.
\end{proof}

\begin{example}\label{ex:zeroA}
Consider type $A_2$ on $s,t$ at $b_s=b_t=0$, $a_s=a_t=-1$.
The ordinary reflection class has two shortest cyclic classes
$\{s\},\{t\}$. The rotations give one shortest cyclic class
$\{st,ts\}$. The cocenter basis is thus $[1]$, $[T_s]$,
$[T_t]$, $[T_{st}]$. On the longest side its center has basis
\[
 1,\qquad 1+T_s+T_t+T_{st}+T_{ts},\qquad
 \sum_{w\in W} T_w .
\]
These expressions follow from the Bruhat intervals of the longest
cyclic classes $\{1\}$, $\{st,ts\}$ and $\{w_0\}$.
At the nilCoxeter specialization $a_s=a_t=0$ the same description
of the top sets gives the center basis
$1,\ T_{st}+T_{ts},\ T_{w_0}$.
At $a_s=a_t=-1$ one can see the extra cocenter coordinate directly.
Each pair in $\{0,-1\}^2$ gives a one-dimensional representation
by assigning these values to $T_s,T_t$. Its trace on the four
representatives is a row of
\[
 \begin{array}{c|rrrr}
 (T_s,T_t)&1&T_s&T_t&T_{st}\\ \hline
 (0,0)&1&0&0&0\\
 (0,-1)&1&0&-1&0\\
 (-1,0)&1&-1&0&0\\
 (-1,-1)&1&-1&-1&1
 \end{array}
\]
whose determinant is $-1$. Three representatives, one per ordinary
class, cannot span the cocenter over a nonzero ring.
\end{example}

\subsection{The odd graph and the ordinary cocenter}
\label{sub:oddtorsion}
Write $Q(H)$ for the ordinary cocenter, retaining arbitrary rank
and the two parameters $a_C,b_C$ on each simple conjugacy class $C$.
For finite type in one parameter, nonfreeness and a jump in
dimension are discussed in \cite[Example~3.4, Proposition~5.1 and
\S5.2]{HeZeroCenter}. For $S_3$ over $\mathbb Z[q]$, He and Schremmer
\cite[paragraph following Theorem~A]{HeSchremmerCoc}
already identify the extra summand $\mathbb Z[q]/(q)$
and its generator, the difference of the images of the two simple generators.
In the standard integral form the same odd-edge exponent
appears as an obstruction to lifting a scalar character
\cite[round~7, \texttt{FINITE\_LIFT\_AND\_TRACE\_QUOTIENT.md},
\S\S2.1, 5]{TangNotes}.
For the role of odd edges in the standard
basis problem when the simple parameters can vary independently,
see \cite[Theorem~1.2]{Huang}. Here we keep the parameters constant
on $C$ and compute the annihilators inside $Q(H)$.

Join distinct generators $s,u$ by an edge if $m_{su}$ is finite
and odd. Give this edge the integer $k_e=(m_{su}-1)/2$.
In each connected component $C$ choose a rooted spanning tree
such that for every $k$ the tree edges of label at most $k$
give the same components as all edges of label at most $k$.
Indeed, for $k=1,2,\ldots$ extend the preceding forest to a
maximal forest on the edges of label at most $k$. Their union
has the required property. Any cycle would be finite and would
already occur at a finite stage.

For a tree edge $e$ with parent $p$ and child $c$ put
$D_e=T_c-T_p$ and write $C(e)$ for its component. Call a nonempty
finite set $A$ of tree edges admissible if each endpoint of any
one edge commutes with both endpoints of every other edge in $A$.
Put $D_A=\prod_{e\in A}D_e$ and
$I_A=\sum_{e\in A}(b_{C(e)}^{k_e})\subseteq R$.

\begin{theorem}[Annihilators of simple differences]\label{th:oddforest}
There is a split injection of $R$-modules
\[
  \bigoplus_{A\ {\rm admissible}} R/I_A
   \longrightarrow Q(H),\qquad 1_A\longmapsto [D_A].
\]
The single-edge summands together give the submodule generated
by all $[T_s]-[T_u]$ for conjugate simple reflections.
In particular, for distinct $s,u\in C$,
\begin{equation}\label{eq:oddann}
 \operatorname{Ann}_R([T_s]-[T_u])=(b_C^{d(s,u)}),\qquad
 d(s,u)=\min_{\pi:s\leadsto u}\ \max_{e\in\pi} k_e ,
\end{equation}
where $\pi$ runs through finite paths in the odd graph.
\end{theorem}
\begin{proof}
Write $P_j(s,u)$ for the alternating product of $2j+1$ letters
beginning with $T_s$. If $B$ commutes with $T_s,T_u$, cyclic
interchange and the quadratic relation give, for $j\ge1$,
\[
 [B(P_j(s,u)-P_j(u,s))]
      =-b_C[B(P_{j-1}(s,u)-P_{j-1}(u,s))].
\]
Indeed, on bringing the two end letters together, the terms
multiplied by $a_C$ cancel by cyclicity of the two even words.
The braid relation at $j=k_e$ gives the asserted annihilation
by taking $B$ to be the product for the other edges of $A$.

To construct a retraction use the commutative algebra quotient
$H^{\rm ab}$ by the two-sided ideal generated by commutators.
The natural map $H\to H^{\rm ab}$ factors linearly through $Q(H)$.
Write $x_s$ for the image of $T_s$. In this quotient the even
braids are automatic. For an odd edge the braid relation is
\[
 0=(x_s x_u)^{k_e}(x_s-x_u)=(-b_C)^{k_e}(x_s-x_u),
\]
by the two quadratic relations. It suffices to impose these
relations on tree edges. Indeed the unique tree path between the
endpoints of any omitted edge uses only labels at most its label.
Sum the differences along that path.

Retain the variables $x_r$ at the roots and replace the variables
at the children by $y_e=x_c-x_p$. Each root has only its monic
quadratic relation. Adjoining a child to the algebra $A_0$ already
constructed imposes exactly
\[
 y_e^2=(a_C-2x_p)y_e,\qquad b_C^{k_e}y_e=0.
\]
The first relation gives the free module $A_0\oplus A_0y_e$,
in which the ideal generated by the second relation is precisely
$b_C^{k_e}A_0y_e$. Thus each step retains the old algebra
injectively. On finite sets of vertices closed under taking
ancestors this gives an additive direct sum indexed by squarefree
monomials in root and edge variables. The coefficient module
for a monomial with edge set $E$ is
$R/\sum_{e\in E}(b_{C(e)}^{k_e})$, also for $E=\varnothing$.
The decompositions agree on inclusion, and every word involves
only finitely many paths to roots. This proves the description
in arbitrary rank.

Project to the monomials $\prod_{e\in A}y_e$ with $A$ admissible
and no root variables. Their coordinates give a left inverse to
the indicated map. Finally telescope $[T_s]-[T_u]$ along the
tree path. Its largest label is $d(s,u)$ by the threshold
property of the tree. The annihilator is the intersection of
the nested ideals on that path, proving~\eqref{eq:oddann}.
\end{proof}

\begin{example}\label{ex:odddihedral}
In $I_2(2k+1)$ with parameters $a,b$ one has
\[
 Q(H)\simeq R^{k+2}\oplus R/(b^k).
\]
The identity, $k$ nontrivial rotation classes and the reflection
class give the free part of Proposition~\ref{prop:singtorsion}. For each rotation
class the two shortest words agree in the
cocenter by cyclic interchange. The only remaining difference
is the difference of the two simple generators. Its annihilator
is $(b^k)$ by Theorem~\ref{th:oddforest}. For the product
$I_2(3)\times I_2(5)$ with constant terms $b_1,b_2$ on its two
components, the two differences also give a product summand
$R/(b_1,b_2^2)$.

In finite irreducible rank three write $c(W)$ for the number of
conjugacy classes. With the parameters indicated below, $Q(H)$ is the direct sum of
$R^{c(W)}$ and the following modules
\[
\begin{array}{c|c}
 A_3 &(R/(b))^3\\
 B_3 &R/(b_{\rm adj})\\
 H_3 &R/(b)\oplus R/(b^2).
\end{array}
\]
Here $b$ is the common constant parameter in $A_3$ and $H_3$, and $b_{\rm adj}$ is
the constant parameter on the edge of
label three in the Coxeter diagram of $B_3$.
Apply the description by elliptic pairs in Section~\ref{sub:weight}.
At full support the conjugacy class is already a class of $W$.
At rank two the elliptic classes are the nonidentity rotation
classes. Interchanging the two generators preserves each such
class. In $B_3$ and $H_3$ the three rank-two exponents are
distinct, so only singleton supports give extra differences.
Theorem~\ref{th:oddforest} and Proposition~\ref{prop:singtorsion}
now suffice.

In $A_3$ with successive letters $s,t,u$ there is also the
difference $D=[T_sT_t]-[T_tT_u]$ from the two conjugate
rank-two supports of type $A_2$. Suppress $T$ in products.
By the two braid relations and cyclic interchange,
\[
 a[tsu]+b[tu]=[stsu]=[tstu]=[stut]=[sutu]
              =a[sut]+b[st].
\]
Thus $bD=0$. Root the tree at $t$. In $H^{\rm ab}$ the image
of $D$ is $x_t(y_{ts}-y_{tu})$. The coordinate of $x_t y_{ts}$
therefore separates this summand from both simple differences.
\end{example}

\subsection{The standard integral form at a coordinate face}
\label{sub:singface}

Let $L$ be a nonnegative integral weight and put $t=v^{-1}$.
Inside the usual Hecke algebra consider the $\Z[t]$-span
$\mathcal B_L$ of the normalized standard elements
$B_w=t^{L(w)}T_w$. Thus
\[
 B_s^2=(1-t^{2L(s)})B_s+t^{2L(s)} .
\]
The algebra $\mathcal B_L^0=\mathcal B_L/t\mathcal B_L$
has involutory generators for zero weights and idempotent
generators for positive weights. Write $Q$ for the ordinary
cocenter functor and $Z$ for the center. A simple conjugacy
class is positive if its common weight is positive.

\begin{theorem}\label{th:singface}
For a Coxeter system of arbitrary rank the following hold.
\begin{enumerate}
\item The cocenter $Q(\mathcal B_L)$ is free over
$\Z[t]$ if and only if it has no $t$-torsion, equivalently
if every positive simple conjugacy class is a singleton.
In that case one shortest representative of each
ordinary conjugacy class gives a basis.
\item The center $Z(\mathcal B_L)$ is free with one
basis element for each finite conjugacy class. Reduction
induces an injection
\begin{equation}\label{eq:singcentral}
       Z(\mathcal B_L)/t Z(\mathcal B_L)
                    \longrightarrow Z(\mathcal B_L^0).
\end{equation}
Its cokernel is free abelian. It is onto if and only if every finite irreducible
component with a positive simple conjugacy class of
size at least two is of type
\[
                  I_2(2j+1)\ (j\ge1),\qquad A_3,\qquad A_4 .
\]
Here $A_2$ is included as $I_2(3)$. Infinite irreducible
components impose no condition on surjectivity.
\end{enumerate}
\end{theorem}

The two questions are different. The cocenter itself
always commutes with specialization as a cokernel.
Part (1) detects relations which acquire torsion in
the integral form. Part (2) detects new central elements
in the specialized algebra.

\begin{proof}
\emph{The cocenter.}
By Proposition~\ref{prop:singtorsion} it remains to
compare shortest representatives. If $s\ne u$ are conjugate simple reflections of weight $a>0$,
Theorem~\ref{th:oddforest} gives
\[
 \operatorname{Ann}_{\Z[t]}([B_s]-[B_u])=(t^{2a d(s,u)}).
\]
In particular the difference is nonzero $t$-torsion.
Conversely suppose all positive simple classes are singletons.
For the comparison of two shortest representatives, take a
finite standard subsystem containing their supports and the
support of a conjugator between them. They remain shortest in
that subsystem. A positive simple class there is a singleton
whenever it is one in the ambient system. Thus equality in the
finite-rank cocenter suffices, by the map induced by inclusion.
Use the reduction for two ordinary shortest
representatives in Section~\ref{sub:torpre} and
Lemma~\ref{lem:twistedspan} with the identity twist.
All simple steps preserve length and hence the class
in the integral cocenter. It suffices to compare the
two shortest elements of a twisted class in a spherical
residue, multiplied on the right by a common element
$n$ normalizing its simple system. Indeed the map from that
twisted cocenter given by $[B_u]\mapsto[B_u B_n]$
is well defined since $n$ is shortest on both sides.
In the finite order case the auxiliary infinite
dihedral factor in Lemma~\ref{lem:twistedspan} may
be given weight zero. Project back by sending its
two generators to $1$.

The induced twist fixes each positive simple generator.
A component containing such a generator is stable and
the twist is trivial on it. To see this, the finite
diagram list of Section~\ref{sub:twcinput} permits
only singletons, even dihedral components and $B_n$
with just the exceptional end positive for $n\ge3$.
The stated vertices determine the diagram automorphism.
On the remaining components the algebra is the group
algebra and the twisted class equality is automatic.
The components can be treated separately, since
classes for stable direct factors are products.
In an even dihedral group shortest rotations in a
class are related by a cyclic shift and each reflection
class has a unique shortest member. For $B_n$ the
number of exceptional letters in a reduced word is
the number of negative entries of the signed permutation,
by the length formula \cite[\S8.1]{BjBr}. It is constant
among shortest representatives by the strong steps
and is minimal in the whole class by nonincreasing
reduction. Hence there is exactly one negative entry
per negative cycle and none elsewhere. All such
representatives are conjugate by ordinary permutations,
by rotating the labels within each matched cycle.
Conjugation by the zero-weight generators acts on
the standard basis by ordinary conjugation. This
proves the integral equality and finishes (1).

\smallskip
\noindent\emph{The center and its reduction.}
Freeness follows from Corollary~\ref{cor:twcintegral}.
The map~\eqref{eq:singcentral} is injective since $t$
is a non-zero-divisor in the whole algebra. To test
surjectivity we give a description which also works
when the zero-weight subgroup is infinite. Use
$G=W_I$, $\widetilde W$ and $\rho_I$ of
Section~\ref{sub:zero}. With the induced positive
weight write $D$ for the corresponding standard
integral form on $\widetilde W$. Then
\begin{equation}\label{eq:singcross}
       \mathcal B_L=D\rtimes G,\qquad
       \mathcal B_L^0=(D/tD)\rtimes G.
\end{equation}
Indeed a generator $g s g^{-1}$ of the positive
system has normalized element $B_g B_s B_{g^{-1}}$.
The positive letters in a reduced word project to a
reduced word of this system, so that $B_{xg}$ is the
respective product for $x$ followed by $g$.
This gives the first equality by~\eqref{eq:zero}
and the second by reduction.

In either crossed product write a central element as
$\sum_g z_g g^{-1}$. For $x$ in the first factor, the coefficient
of $g^{-1}$ in the commutation identity is
$xz_g=z_g\,g^{-1}(x)$. Replacing $x$ by $g(x)$ gives
$z_g x=g(x)z_g$, exactly the $g$-twisted centralizer condition.
Thus the inverse in the group coordinate leaves the index $g$
in the orbit description below.
Commutation with $G$ gives $z_{hgh^{-1}}=h(z_g)$. Before reduction use the
normalized basis of Corollary~\ref{cor:twcintegral}
in the $g$-twisted centralizer. After reduction use
the basis of Theorem~\ref{th:singzero}(2), making
its coordinates on all longest elements the indicator
of the indexing cyclic class. This last change is
unitriangular. Subtract the already normalized lower
columns in decreasing order of length, since the
coefficients on every longest cyclic class are
constant by~\eqref{eq:singaction}. Only finitely
many columns enter. These bases are permuted by
conjugation, by their defining coordinates.

Consequently the two centers have bases of orbit
sums over finite $G$-orbits of pairs
\[
   (g,\mathcal O),\qquad (g,\Sigma)
   \quad\big(\Sigma\subseteq\mathcal O_{\max}\big)
\]
respectively. Here $\mathcal O$ is a finite
$g$-twisted class in $\widetilde W$ and $\Sigma$
a cyclic class of its longest members, using length
in $\widetilde W$. The first orbits are precisely
the finite conjugacy classes of $W$, since conjugating
$xg$ by $\widetilde W$ gives its twisted class times
$g$. Each has a finite nonempty set of second orbits
above it. By the normalized coordinates, reduction
sends its basis element to the sum of their basis
elements. In particular surjectivity is exactly the
absence of splitting into more than one such orbit.
In fact, if $\Omega_{\mathcal O}$ denotes the finite set of
orbits above a finite conjugacy class $\mathcal O$, the cokernel is
\[
 \bigoplus_{\mathcal O\ {\rm finite}}
   \Z^{\Omega_{\mathcal O}}/\Z\mathbf 1 .
\]
Each all-ones vector is primitive, giving the freeness assertion.
The test is componentwise also in arbitrary rank. An element
uses only finitely many irreducible components, and all its
conjugates are trivial on the remaining ones. The pairs above
its class are products on these finitely many components,
with the identity pair on every other component.
By Corollary~\ref{cor:twcclass} an infinite-rank irreducible
component has no finite conjugacy class except $\{1\}$.
The latter has just one pair above it.

\smallskip
\noindent\emph{The component test.}
In irreducible affine type take the coroot lattice and the
quadratic parameters of $\mathcal B_L$. The integral Bernstein
orbit sums recalled in Section~\ref{sub:twcinput} specialize to
the corresponding basis at $t=0$
\cite[Theorems~1.9.1 and~2.6.3]{SchmidtIntegral}.
Thus the map is onto on that component. In an infinite irreducible
nonaffine component the identity is the only finite conjugacy class
by Section~\ref{sub:twcinput}, and it cannot split.

Take a finite irreducible component with longest
element $w_0$. A zero weight on the component gives
a group algebra. At a strictly positive weight the
test asks whether all longest members of each ordinary
class are connected by cyclic steps. In type $A_{n-1}$
the result of K\"onig recalled in Section~\ref{sub:twcinput}
gives this precisely for $n\le5$, since two different
even parts require at least six letters and
$(4,2,1^{n-6})$ works for every $n\ge6$. In odd
dihedral type there is only one longest reflection,
and rotations are connected as before.

In the other simply laced irreducible diagrams and
in $H_3,H_4$ the opposition automorphism induced by
$w_0$ fixes two adjacent vertices $s,u$ on an odd
edge. Indeed for $D_n,E_6,E_7,E_8$ the branching
vertex has a fixed neighbour under any diagram
involution. The diagrams of $H_3,H_4$ have no
nontrivial symmetry. Twisted conjugation preserves length
parity, so $s$ and $u$ are shortest in their twisted class.
The elements $s w_0,u w_0$ are conjugate by the dihedral subgroup
on this pair and are longest in their class. Right multiplication
by $w_0$ reverses length and converts this class to
a twisted class of simple reflections. A simple
twisted conjugation preserving length at $s$ can
only keep $s$ or replace it by its opposition image,
by exchange. Thus the two cyclic classes differ.

It remains to treat the even dihedral groups,
$B_n$ and $F_4$, including weights with zero
coordinates. Here $w_0$ is central. In even
dihedral type this follows from the alternating
word, in $B_n$ from the signed model and in $F_4$
from the fact that opposition preserves simple
conjugacy classes. Multiplication by $w_0$ reverses
the number of positive letters, in the sense that
the new number is the total in $w_0$ minus the
old one. It takes twisted classes in the description
above to twisted classes, transporting the action
of $G$ and interchanging longest and shortest
cyclic classes. Indeed it commutes with conjugation
by every element, including the simple generators
of $\widetilde W$, and its image in $G$ is central.

If $s,u$ are distinct conjugate positive simples,
their class therefore gives splitting on the
shortest side. Its least positive length is one,
and $s,u\in\widetilde S$ give different $G$-orbits
of shortest cyclic classes. In fact the group
component is $1$, a cyclic step cannot change a
simple reflection, and $G$ cannot conjugate $s$
to $u$ by support in the standard parabolic
$W_{I\cup\{s\}}$. Conversely, for singleton
positive classes the cocenter equality in (1)
precludes such splitting for any shortest class.
For clarity, in the special fiber the cocenter
of~\eqref{eq:singcross} is the direct sum of the
$g$-twisted cocenters of $D/tD$ modulo transport
by $G$. This follows by taking commutators first
with $D/tD$ and then with group elements, which
together generate the algebra. Thus the basis
of Theorem~\ref{th:singzero}(1) gives one basis
element per $G$-orbit of shortest cyclic classes.
All those lying over one ordinary class have
equal images. To see this, start at any member
of least positive length in the class and reduce
to an ordinary shortest representative. Every
strict decrease deletes two zero-weight letters,
hence still gives equality by conjugation by a
unit of $G$. Equal-length steps also give equality,
and (1) identifies the ordinary shortest members.
The least positive length here means the minimum
number of positive letters, possibly zero.
This proves the converse and completes (2).
\end{proof}

\begin{example}\label{ex:singface}
In $A_2$ on $s,u$ with equal weight one, the cocenter of
the standard integral form satisfies
\[
             t^2([B_s]-[B_u])=0,\qquad
                         [B_s]\ne[B_u].
\]
Indeed $[B_{sus}]=[B_{usu}]$ and the two cyclic
reductions have the same length-two term. The
center still specializes onto the full center.
\roomfor{10}
In $B_n$ let $b$ be the weight at the exceptional end and $a$
the weight of the adjacent transpositions. The following entries
follow from Theorem~\ref{th:singface}.
\[
\begin{array}{llcc}
\toprule
\text{Type}&\text{Weight}&\text{Free cocenter}&
 \text{Center surjects}\\
\midrule
 A_2& L(s)=L(u)>0&\text{no}&\text{yes}\\
 B_n,\ n\ge3& a=0,\ b\ge0&\text{yes}&\text{yes}\\
 B_n,\ n\ge3& a>0,\ b\ge0&\text{no}&\text{no}\\
 I_2(\infty)& L\ge0&\text{yes}&\text{yes}\\
\bottomrule
\end{array}
\]
Indeed the adjacent transpositions in $B_n$ form a nonsingleton
simple class, whereas the exceptional end is a singleton. In
infinite dihedral type both simple classes are singletons.

For example, in $B_3$ label the nodes $r,s,u$ in diagram order,
with $m_{rs}=4$, $m_{su}=3$, $L(r)=0$ and $L(s)=L(u)>0$.
Here $G=\langle r\rangle$ and $\widetilde S=\{s,rsr,u\}$ has
type $A_3$ by \cite[Corollary~3.1]{Gal} and \cite[Theorem~1.8]{BonDyer}. The three
indicated generators are the shortest
members in the positive system of the reflection class of $s$,
in the component with group coordinate $1$. Their cyclic classes
are singletons. Conjugation by $r$ interchanges $s$ and $rsr$ and
fixes $u$. There are therefore two orbits. Multiplication by the
central longest element exchanges the minimum with the maximum
of the corresponding class. Thus one central basis vector reduces
to a sum of two normalized vectors.
\end{example}

\section{Completed cocenters and finite-order classes}\label{sec:frob}
\subsection{Completion and reduction}\label{sub:hensp}
Fix a nonnegative integral weight $L$ in finite rank. Write
$t=v^{-1}$ and $\HH=\HH_L$. For a coefficient ring $A$
write $\widehat{\HH}_A$ for the Laurent series
\[
 \sum_{j\ge j_0} t^j h_j,\qquad h_j\in\bigoplus_{w\in W} A T_w.
\]
For $A=\Z$ abbreviate this to $\widehat{\HH}$.
The uniform bound $B=M(L)$ gives
\[
 \operatorname{ord}_t(xy)\ge
 \operatorname{ord}_t x+\operatorname{ord}_t y-B .
\]
Multiplication is well defined and continuous, with identity $T_1$.
The trace and matrix operations extend continuously.
We use $\operatorname{Tr}$ for the sum of the diagonal entries.

For this topology the continuous cocenter is the quotient by
the closure of the $A((t))$-linear span of commutators. We give
it explicit coordinates in Section~\ref{sub:cocent}.
\begin{lemma}\label{lem:completionapprox}
For a number field $k$, every matrix idempotent over $\widehat{\HH}_k$
is a limit of matrix idempotents whose coefficients belong to the
ring of integers of $k$ with finitely many rational primes inverted.
\end{lemma}
\begin{proof}
Let $P^2=P$. Approximate $P$ by a finite truncation $a$ of its Laurent
series. All coefficients of $a$ belong to such a localization $A$.
Set $\nu(x)=\operatorname{ord}_t x-B$, with entrywise minimum
order for matrices, so $\nu(xy)\ge\nu(x)+\nu(y)$. As the truncation
improves, $\nu(a^2-a)$ tends to infinity and $\nu(a)$ is bounded below.
For $h'=3h^2-2h^3$,
\[
 h'-h=(1-2h)(h^2-h),\qquad
 (h')^2-h'=(h^2-h)^2\bigl(4(h^2-h)-3\bigr).
\]
Choose a uniform lower bound $C\le\min(-B,\nu(a))$ for the
truncations and take one with $\nu(a^2-a)>B$. If $\nu(h)\ge C$
and $d=\nu(h^2-h)>B$, the formulas give
\[
 \nu((h')^2-h')\ge 2d-B,\qquad
 \nu(h'-h)\ge d+C>C .
\]
Thus the iterates retain the lower bound. Their defects tend to
zero and the order of each increment is at least $\nu(a^2-a)+C$.
Iteration gives an idempotent over $\widehat{\HH}_A$ arbitrarily
close~to~$P$.
\end{proof}

\begin{lemma}[Power operation, {\cite[Lemma~3.1]{VZ}}]\label{lem:poweroperation}
In characteristic $p$, for a prime $p$, the operation
$[x]\mapsto[x^p]$ on the ordinary cocenter is additive and Frobenius
semilinear. For matrices it is compatible with the cocenter-valued
matrix trace.
\end{lemma}
\begin{proof}
For the algebraic assertion we use the degree-zero case recalled
in Section~\ref{sub:cocpre}. It remains to check compatibility
with the matrix trace.
For a matrix power, cyclic rotation of the indices leaves only
constant cycles of indices after reduction modulo $p$.
Consequently the cocenter image of $\operatorname{Tr}(X^p)$
equals the power operation applied to the image of $\operatorname{Tr}(X)$.
We treat continuity after Lemma~\ref{lem:cocdeg}.
\end{proof}

\subsection{The cocenter class of an idempotent}\label{sub:cocent}

Fix a nonnegative integral weight and let $B=M(L)$.
The reduction of Lemma~\ref{lem:torpowers} assigns to
$T_w$ a finite linear combination of the chosen minimal
representatives. By Theorem~\ref{th:cocbasis} the
result is independent of the choices. Denote this
map by $\mathcal R$, with values in the free module
on the conjugacy classes.

For a pathwise estimate of finite-dimensional character
traces using the sum of the weights of scalar steps,
see \cite[round~17, \texttt{r17\_cocenter\_return\_budget.md},
\S10, (10.1)]{TangNotes}. Here we bound that sum uniformly
along every nonzero branch.
\begin{lemma}\label{lem:cocdeg}
Each coefficient in $\mathcal R(T_w)$ has degree at
most $B$, uniformly in $w$ and in the choices of
cyclic shifts and shortening steps.
\end{lemma}
\begin{proof}
Follow one nonzero branch to a minimal element.
Write $d$ for the sum of $L(s)$ over the shortening
steps in which the term with factor
$\xi_s=v^{L(s)}-v^{-L(s)}$ was taken. Such a term has
$L(s)>0$. Let $m$ count all cyclic shifts and shortenings in
this branch, including those without a scalar factor.
We show $d\le B$.

Carry out the same choices inside a long power $T_w^r$,
with $r>m$. At a cyclic shift $ab\mapsto ba$,
$j$ consecutive copies can be written
$T_a(T_bT_a)^{j-1}T_b$, leaving $j-1$ consecutive
copies of the new word between outside factors.
At a shortening $s\cdot z\cdot s$ expand all $j-1$
internal squares $T_s^2$ in the same way. The two
resulting choices give the summands
\[
         T_s T_z^j T_s,\qquad
         \xi_s^{j-1}(T_sT_z)^j T_s .
\]
Thus at least $r-m$ copies of each chosen scalar
factor can be extracted. In the remaining product choose the
crossing at every step. This gives a term with coefficient one
before any like terms are collected. All monomial multiplicities
in the formal variables $\xi_s$ are nonnegative. Delete the
monomials containing a zero-weight fold. Every other monomial
has positive leading coefficient after evaluation, so the highest
degree survives. Consequently
\[
              (r-m)d\le\deg T_w^r\le(r-1)B,
\]
where the degree is the maximum of the coefficient
degrees. Let $r$ tend to infinity. A final strong
conjugation between minimal elements has no scalar
factor, completing the proof.
\end{proof}

By Theorem~\ref{th:cocbasis} the map $\mathcal R$ is
the cocenter map over every coefficient ring used below.
By Lemma~\ref{lem:cocdeg} it extends
continuously to the completed algebra of
Section~\ref{sub:hensp}, with values in Laurent series
on the conjugacy classes, of finite support at each
power of $t$. In fact $\operatorname{ord}_t\mathcal R(x)\ge
\operatorname{ord}_t x-B$, and the section does not lower order.
A commutator of two completed elements is a limit of
commutators of their finite truncations.
Thus $\mathcal R$ annihilates the closed span of commutators, and its kernel is exactly that span.
Indeed the section choosing $T_u$ is continuous and
an element minus the section of its image is a limit
of the corresponding differences for finite truncations.
For matrices write $[P]=\mathcal R(\operatorname{Tr}P)$.

In characteristic $p$ the continuous extension of the power
operation is now well defined. If $x$ belongs to the closed
commutator span, approximate it by finite sums of commutators.
Lemma~\ref{lem:poweroperation} kills their $p$th powers in the
quotient. Continuity of multiplication and closedness of the
kernel give the same conclusion for $x$. The additivity and
matrix identities pass to the limit as well.
\begin{lemma}\label{lem:cocescape}
For an infinite order minimal representative $u$,
the classes occurring in $\mathcal R(T_u^j)$ have
infinite order and minimal length at least $j$.
\end{lemma}
\begin{proof}
We may change the minimal representative within the class.
Indeed the strong conjugations and length-preserving cyclic
steps in the proof of Lemma~\ref{lem:torpowers} conjugate the
standard elements by units. This gives equality of the entire
cocenter classes of corresponding powers.
As in Lemma~\ref{lem:torpowers} use $u=n\cdot a$
from~\eqref{eq:torstraight}, so $T_u^j\in T_{n^j}\HH_I$.
Keep the axis and residue of Section~\ref{sub:torpre},
in coordinates in which the residue is $W_I$.
The axis is fixed pointwise by $W_I$ and $n$ acts
by translation on it, as in the proof of
\cite[Proposition~6.2]{MarquisCyclic}.
Hence $n^j b$ for every $b\in W_I$ translates the
same axis. That proposition, applied with the same
open segment, shows that minimization of length under
conjugation by $W_I$ already attains the minimum under
$W$. Each such conjugate is in $n^j W_I$ and has
length at least $j\ell(n)$.

Put $\sigma=\operatorname{Ad}(n^j)|_{W_I}$.
It permutes the simple generators in $I$ and preserves their parameters.
Length additivity on both sides gives
$T_{n^j}A=\sigma(A)T_{n^j}$ for $A\in\HH_I$.
Consequently $B\mapsto[T_{n^j}B]$ annihilates
$AB-B\sigma(A)$ for $A,B\in\HH_I$.
By Theorem~\ref{th:cocbasis} it suffices to take $B=T_b$
with $b$ of minimum length in its $\sigma$-twisted class.
Indeed,
\[
  \sigma(x)(n^j b)\sigma(x)^{-1}
     = n^j x b \sigma(x)^{-1} \qquad(x\in W_I),
\]
and $\ell(n^j b)=j\ell(n)+\ell(b)$.
Thus these terms are precisely of the required kind by the
axis argument above. This spanning argument commutes with
reduction of coefficients.
\end{proof}

Use the cyclotomic splitting field $k=\Q(\zeta_m)$
fixed in Section~\ref{sub:spchar}.
Write $\widehat{\HH}_k$ for the completed algebra
with coefficients in $k$. For each $\chi$ of each
maximal spherical parabolic choose a diagonal matrix
unit $E_{J,\chi}$ in its block, zero on the other
blocks, using the split matrices of that section.

\begin{theorem}\label{th:cocproj}
The $\Q$-span of the classes $[P]$ of
all matrix idempotents over $\widehat{\HH}_k$ has a
basis consisting of $c_{\rm tor}(W)$ of the classes
$[E_{J,\chi}]$. All its elements are supported on
finite order classes. No cell hypothesis is needed.
\end{theorem}

\begin{proof}
The $[E_{J,\chi}]$ are supported on finite order
classes since reduction of elements of $W_J$ can be
performed inside $W_J$. Over $k(v)$ these vectors
span all the finite order coordinates. Indeed each
finite order class has a minimal representative in
some $W_J$, and the diagonal matrix units span the
finite cocenter. Choose a basis from these vectors
and denote it by $b_1,\ldots,b_c$, where
$c=c_{\rm tor}(W)$.

First suppose all coefficients of $P$ lie in the ring of integers of $k$ with
finitely many rational primes inverted.
After enlarging the finite set of inverted primes we may
also reduce the chosen matrix units, the matrix of the
$b_i$ in the finite-order coordinates and its inverse.
Indeed, for each of the finitely many rational functions
it suffices to invert the leading coefficient of its
denominator at $t=0$, after removing a power of $t$.
For every remaining prime $p$ reduce at a prime ideal
$\mathfrak p$ above $p$ and work over
$\kappa(\mathfrak p)((t))$.
Use the identity $P=P^p$.
In characteristic $p$ the operation
$[h]\mapsto[h^p]$ is well-defined and Frobenius
semilinear, by Lemma~\ref{lem:poweroperation}, also for matrix traces.
For series use continuity for this fixed $p$ and
the continuous section of $\mathcal R$.
Finite order representatives have powers supported
in the finite order coordinates. By
Lemma~\ref{lem:cocescape} every infinite order
coordinate of minimal length less than $p$ therefore
vanishes on $[P]$ after reduction. Letting $p$ grow
proves vanishing of all infinite order coordinates
in characteristic zero.

Write $[P]=\sum_i a_i b_i$ with $a_i\in k((t))$.
Over the localizations just chosen, the $a_i$ also have series
with integral coefficients. The reduced $b_i$ are independent
and fixed by the power operation, since they come from idempotents.
Thus the reduction
of each $a_i$ equals its own $p$th power and belongs
to $\mathbb F_p$. For a fixed class and a fixed power of $t$, a nonzero
coefficient can vanish at only finitely many prime ideals.
Moreover the roots of $X^p-X$ in $\kappa(\mathfrak p)((t))$
are precisely the elements of $\mathbb F_p$.
Coefficientwise this first gives
$a_i\in k$. For $p$ prime to $m$ let
$\sigma_p(\zeta_m)=\zeta_m^p$. Then
$\sigma_p(a_i)-a_i$ reduces to zero above every
sufficiently large $p$. There are only finitely many
possible differences and each nonzero difference
can vanish modulo only finitely many primes.
Consequently $\sigma_p(a_i)=a_i$ for all sufficiently
large $p$. These automorphisms generate the Galois
group. Indeed every invertible residue modulo $m$
is represented by a positive integer prime to any
prescribed finite list of additional primes, by
the Chinese remainder theorem. Factor that integer
into primes. This proves $a_i\in\Q$.

Finally, approximate an arbitrary matrix idempotent
by idempotents over such localizations by Lemma~\ref{lem:completionapprox}. The indicated
$\Q$-span is closed, since in the chosen coordinates
a convergent sequence of constants is eventually
constant. The reverse containment follows from the
matrix units themselves.
\end{proof}

For the scalar trace of an idempotent generating a finite-dimensional
absolutely irreducible left ideal in the completion compare
\cite[round~18, \texttt{main\_progress.md}, 14 November, 08:20 UTC,
part~5]{TangNotes}. We obtain an integral expansion of the continuous
cocenter class for an arbitrary matrix idempotent.
\begin{corollary}\label{cor:cocintegral}
For a matrix idempotent $P$ over $\widehat{\HH}$ there
are integers $m_{J,\chi}$ with
\[
 [P]=\sum_{J,\chi}m_{J,\chi}[E_{J,\chi}],\qquad
 (\tau\circ\operatorname{Tr})(P)
    =\sum_{J,\chi}m_{J,\chi}/(s_{J,\chi})_L .
\]
\end{corollary}
\begin{proof}
Theorem~\ref{th:cocproj} and integral reduction give
$[P]=\sum_u a_u[T_u]$ with $a_u\in\Z((t))$, over
minimal finite order representatives $u\in W_{J(u)}$.
Replace $[T_u]$ by $\sum_\chi\chi_L(T_u)[E_{J(u),\chi}]$.
The characters lie in $\mathcal O_k[v,v^{-1}]$ by
integrality of the eigenvalues of the regular action
and integral closedness. In the basis $b_i$ of that
theorem both $[P]$ and all matrix unit classes have
constant rational coordinates.
If $[E_{J,\chi}]=\sum_i r_{i,J,\chi} b_i$ and
$[P]=\sum_i q_i b_i$, then $r_{i,J,\chi},q_i\in\Q$.
Consequently
\[
 q_i=\sum_{u,\chi}r_{i,J(u),\chi}
           [t^0]\bigl(a_u\chi_L(T_u)\bigr).
\]
Thus we can replace
$a_u\chi_L(T_u)$ by its constant term and then apply
a rational linear map $k\to\Q$ fixing $1$ and taking
$\mathcal O_k$ into $\Z$. Such a map exists since $1$
is primitive in the ring of integers. Apply the
standard trace for the second assertion.
\end{proof}

\begin{example}\label{ex:dihedraltrace}
Let $W=I_2(\infty)=\langle s,r\rangle$, with positive integer
weights $a=L(s)$ and $b=L(r)$. There are three finite-order
conjugacy classes, those of $1,s,r$. The corresponding independent
completed cocenter vectors may be taken as
\[
 [1],\quad
 \left[\frac{T_s+v^{-a}}{v^a+v^{-a}}\right],\quad
 \left[\frac{T_r+v^{-b}}{v^b+v^{-b}}\right].
\]
The last two idempotents project onto the positive characters of
the respective two-dimensional parabolic algebras.
The three vectors span the finite-order coordinates over $\Q(v)$
by their coefficient matrix at $1,s,r$. Theorem~\ref{th:cocproj}
shows that the cocenter class of every completed matrix idempotent is
a rational constant linear combination of these vectors.
Its trace is thus a rational combination of $1$,
$(1+v^{2a})^{-1}$, and $(1+v^{2b})^{-1}$.
When $a=b$ the last two trace values agree, although their
cocenter classes are distinct.
\end{example}

\begin{example}\label{ex:rankonetrace}
For $W=A_1$ with one generator $s$ of positive weight $a$,
there are two simple idempotents
\[
 E_+=\frac{T_s+v^{-a}}{v^a+v^{-a}},\qquad
 E_-=\frac{v^a-T_s}{v^a+v^{-a}}.
\]
They are orthogonal and sum to $1$. The algebra is commutative,
so it equals its cocenter. Over a splitting field the class of a
completed matrix idempotent is $m_+[E_+]+m_-[E_-]$, where $m_\pm$
are the nonnegative integer ranks on the two factors.
The coefficients of $T_1$ are
$(1+v^{2a})^{-1}$ and $v^{2a}(1+v^{2a})^{-1}$ respectively.
Thus the integral trace expression realizes two distinct
inverse Schur elements even in rank one.
\end{example}

\end{document}